\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={How Many Initial Windows Predict a Spin Wave?},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Lip}{Lip}

\DeclareMathOperator{\med}{med}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}

\newcommand{\ifrelayfig}[2]{\IfFileExists{assets/Relay.pdf}{#1}{#2}}

\begin{document}

\title{How Many Initial Windows Predict a Spin Wave?}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.2.0, 2 January 2027}

\begin{abstract}
We determine the initial spatial data, measurement precision, and sample complexity required to predict a diffusively scaled spin wave in the zero-field easy-axis spin-$1/2$ XXZ chain at fixed inverse temperature $0\le\beta<\infty$. Given exact reduced density matrices on every union of at most $k$ sliding windows of sublinear width $w_L\to\infty$, $w_L=o(L)$, the minimax prediction error reduces to a static Gaussian problem driven by initial spin fluctuations on scale $L$ and exterior spin-even conserved charges on scale $L^2$. An operator likelihood band $(1-a)\rho\le\Gamma\le(1+a)\rho$ yields finite required orders. For a fixed cosine train at $\beta=0$, $D(\Gamma\|\rho)\le 1/2$~nat, and fixed thermal mean energy, the least order at tolerance $0.075$ is four inside $0.2\rho\le\Gamma\le 1.8\rho$, whereas removing the band makes every fixed order fail. With thermal mean energy fixed and $D(\Gamma\|\rho)\le C$ as the sole tail constraint, allowing $k$ to grow with $L$ reveals two strictly separated error plateaus $0<B_2<A$ for every $C>0$, with exact order thresholds $\Theta(\sqrt{L/w_L})$ between them and $\Theta(L/\sqrt{w_L})$ below $B_2$; writing $m=L^2/w_L$, high-accuracy prediction below $B_2$ obeys $K(\varepsilon,\delta)\asymp\max\{\sqrt{m},\,m/\log(1/\delta)\}$ under per-matrix trace-norm error $\delta$ for sufficiently small $\delta$, and $\log(1+S)\asymp m/k$ for $C_0\sqrt m\le k\le m$, in contrast to polynomial copy cost under a likelihood band. We then remove the block-count cap and compare real versus complex local measurements on the same disjoint width-$w$ blocks for the time-even spin wave $Y_e=(Y_++Y_-)/2$ at $\beta>0$ and $C_\beta\log L\le w=o(L)$. Although a thermal $YY$-bond relay makes exact real records asymptotically error-free, a stopped bond vote and boundary-deletion norm bounds establish a sharp resource separation across the direct real prediction radius $R_{\mathrm{dir}}>0$: for every fixed $0<\varepsilon<R_{\mathrm{dir}}$, complex local effects need $S_{\mathbb{C}}=\Theta(1)$ copies while real local effects require $S_{\mathbb{R}}=\exp[\Theta(L^2/w)]$ copies and per-product precision $\log(1/\delta_*)=\Theta(L^2/w)$, whereas for $\varepsilon>R_{\mathrm{dir}}$, already $S_{\mathbb{R}}=O_\varepsilon(1)$. Compact comparisons cover the finite-coupling repulsive Bose gas, the ballistic spin clock, and classical hard rods.
\end{abstract}

\maketitle

\section{Problem, setup, and the fixed-order benchmark}

Ballistic fluctuation theory transports initial thermal fluctuations~\cite{BMFT}, hydrodynamic projections organize linear Euler transport~\cite{Doyon2020}, fluctuation feedback enters diffusive gradient expansions~\cite{LR,HR}, and a fluctuating displacement underlies the screening picture of easy-axis spin transport~\cite{GV,Y}. These descriptions suggest measuring the initial spin jointly with the conserved charges that cross it. How much joint spatial data is actually necessary, how many independent copies of an unknown preparation must be consumed, and whether local measurements may be restricted to real operators depend on both the class of admissible preparations and the structure of the instrument.

This article answers these questions rigorously for the zero-field easy-axis XXZ chain, building on the published microscopic strong approximation of Ref.~\cite{Spin} and organizing the theory in three stages:
\begin{enumerate}
\item \emph{Fixed window order} (Secs.~I--II, V, and the Appendix): exact minimax radii for fixed $k$-window records under bounded likelihood ratios, total relative entropy, and intermediate convex tail budgets, together with the certified fixed-order benchmark at tolerance $0.075$ and compact comparisons to the repulsive Bose gas, the ballistic spin clock, and classical hard rods.
\item \emph{Growing window order, noise, and copy cost for full complex matrices} (Sec.~III): on the easy-axis XXZ chain under total relative entropy alone, two strictly separated static plateaus $0<B_2<A$ for every budget $C>0$, exact growing-order thresholds $\Theta(\sqrt{L/w_L})$ and $\Theta(L/\sqrt{w_L})$, exact trace-norm noise and exponential copy laws below $B_2$, and the polynomial sampling contrast restored by a likelihood band.
\item \emph{Real versus complex local measurements of the time-even spin wave} (Sec.~IV): granting both instruments the exact same \emph{unlimited} number of disjoint width-$w$ blocks on each copy, we isolate a sharp separation in the same time-even signal $Y_e=(Y_++Y_-)/2$ at $\beta>0$. A thermal $YY$-bond relay makes \emph{exact} real records asymptotically accurate, yet a stopped-bond-vote upper bound and a boundary-deletion lower bound establish an exponential real-versus-complex gap in fresh copies and per-product precision everywhere below the direct real prediction radius $R_{\mathrm{dir}}>0$, collapsing to constant copies above $R_{\mathrm{dir}}$.
\end{enumerate}

\emph{Model and order of limits.}---Consider the spin-$1/2$ easy-axis XXZ chain with $S=\boldsymbol{\sigma}/2$, $z=S^z$, and open ends,
\begin{align*}
H &= \sum_i h_i, \qquad J \ne 0, \quad \Delta = \cosh\eta > 1, \\
h_i &= J\bigl(S_i^x S_{i+1}^x + S_i^y S_{i+1}^y + \Delta z_i z_{i+1}\bigr).
\end{align*}
The zero-field reference Gibbs state is $\rho = e^{-\beta H}/\Tr e^{-\beta H}$ at fixed $0 \le \beta < \infty$, with expectation $\omega(\cdot)=\Tr\rho(\cdot)$ and bulk susceptibility $\chi = \sum_i \omega(z_0 z_i)>0$. A trial state is any density matrix $\Gamma$ in the specified preparation class; no commutation with $H$ is assumed, so arbitrary quantum coherences are admitted. Throughout, we take the infinite-volume limit first (open boxes whose boundaries lie outside the preparation, energy-compensation, and propagation regions; buffers of order $L^4$ suffice for the fixed-order trace constructions, and arbitrarily long remote regions for general volume-first lower bounds), then send the wavelength scale $L \to \infty$ at fixed test profile, clock, spatial cutoffs, and local operator approximants, and refine the local approximants and spatial cutoffs last. All limiting radii and asymptotic resource laws bound the corresponding upper and lower limits in this order.

\emph{Reading.}---Fix a real smooth compactly supported test profile $f$ normalized by $\chi\|f\|_2^2 = 1$, and set $Z_L(f) = L^{-1/2}\sum_i f(i/L) z_i$. The baseline goal is to predict the scalar expectation $\Tr\Gamma Y_L$ of the forward diffusively scaled spin wave
\begin{equation}
\begin{aligned}
Y_L &= \alpha_{L^2\tau} Z_L(f), \qquad \tau > 0, \\
\alpha_t A &= e^{itH} A e^{-itH}.
\end{aligned}
\label{eq:reading}
\end{equation}
Its limiting thermal root-mean-square (rms) is unity; an error $\varepsilon$ in $Y_L$ corresponds to $\varepsilon/\sqrt{L}$ for the weak spin density $L^{-1}\sum_i f(i/L)z_i$. In Sec.~IV we also consider the backward wave $Y_- = \alpha_{-L^2\tau} Z_L(f)$ alongside $Y_+ = Y_L$, and their unrenormalized time-even and time-odd combinations $Y_e = (Y_+ + Y_-)/2$ and $Y_o = (Y_+ - Y_-)/2$, retaining the single-time thermal unit throughout.

\emph{Preparation classes.}---We consider three convex classes of density matrices relative to $\rho$: the two-sided operator likelihood band
\begin{align*}
(1-a)\rho \le \Gamma \le (1+a)\rho, \qquad 0 < a \le 1,
\end{align*}
the total quantum relative entropy ball
\begin{align*}
D(\Gamma\|\rho) = \Tr[\Gamma(\log\Gamma - \log\rho)] \le C, \qquad C > 0
\end{align*}
(in nats), and their intersection. In addition, we track the exact thermal total mean energy constraint $\Tr\Gamma H = \omega(H)$ (a mean constraint, without imposing a sharp energy shell). At $\beta=0$ we also analyze a one-parameter family of intermediate convex tail budgets between bounded likelihood ratios and relative entropy.

\emph{Records, noise, and copies.}---Fix a window width $w_L \to \infty$ with $w_L = o(L)$. An \emph{exact order-$k$ record} supplies the complete initial reduced density matrix $\Gamma_U$ on every union $U$ of at most $k$ sliding intervals of length at most $w_L$. Locations, separations, and overlaps are unrestricted; this includes contacts, both operator orderings, and arbitrary entangled observables across the $k$ intervals. Order zero supplies only the common class data. The exact minimax radius $\mathcal{R}_k$ is the limiting best worst-case absolute prediction error given the order-$k$ record; at finite volume it equals half the supremum gap between two admissible states with identical records, attained by predicting the midpoint of each compatible interval. For several target means under maximum absolute loss, the minimax radius is the largest scalar radius.

To measure finite-resource costs, we evaluate two operational models alongside exact records:
\begin{itemize}
\item \emph{Adversarial per-matrix noise:} every full reduced matrix $\Gamma_U$ on a union of at most $k$ intervals is reported as $\widehat{\Gamma}_U$ with ordinary trace-norm error $\|\widehat{\Gamma}_U - \Gamma_U\|_1 \le \delta$ (not half that norm). Write $K(\varepsilon,\delta)$ for the least order $k$ achieving worst-case error at most $\varepsilon$.
\item \emph{Adaptive fresh copies (shots):} the observer receives $S$ independently prepared copies of $\Gamma$. On each copy, based on all previous classical outcomes, the observer selects an allowed collection of intervals before accessing the copy, performs an arbitrary allowed joint positive operator-valued measure (POVM) on that collection, and outputs an estimate $\widehat{\mu}$ after all $S$ copies with worst-case probability $\Pr(|\widehat{\mu}-\Tr\Gamma Y|\le\varepsilon)\ge 2/3$.
\end{itemize}
In Sec.~III each copy permits at most $k$ sliding windows with unrestricted complex joint POVMs. In Sec.~IV each copy permits an \emph{unlimited} collection of disjoint intervals of width at most $w$ with one local POVM per interval and unrestricted classical processing of all simultaneous outcomes, differing only in whether the local effects must be real symmetric in the sitewise $S^z$ basis or may be complex.

\begin{figure}[t]
\includegraphics[width=\columnwidth]{windows.pdf}
\caption{(a)~Schematic sliding windows of width at most $w_L = o(L)$ probing the two scales of the initial preparation: spin fluctuations on scale $L$ and exterior even charges on scale $L^2$. (b)~Certified fixed-order minimax bounds for the cosine-train benchmark at $\beta=0$ and fixed thermal mean energy: in the operator band $0.2\rho\le\Gamma\le 1.8\rho$, $\mathcal{R}_3>0.083$ lies above and $\mathcal{R}_4<0.062$ lies below the tolerance $0.075$, whereas without the band at $D(\Gamma\|\rho)\le 1/2$~nat, $\mathcal{R}_k>0.45$ persists at every fixed $k$.}
\label{fig:windows}
\end{figure}

\emph{Fixed-order benchmark.}---Figure~\ref{fig:windows} illustrates the fixed-order dichotomy on one concrete apparatus. Set $\beta=0$, total relative entropy $D(\Gamma\|\rho) \le 1/2$~nat, and $\Tr\Gamma H = \omega(H)$, using a broad smooth cosine train of scaled frequency $1/\sqrt{B\tau}$ (with $B$ defined in Eq.~\eqref{eq:kernel} and a finite envelope fixed once by the Appendix and Sec.~6 of the Supplemental Material~\cite{SM}). Inside the operator band $0.2\rho \le \Gamma \le 1.8\rho$ (which automatically lies inside the $0.5$-nat ball), the least order at tolerance $0.075$ is exactly four: $\mathcal{R}_3 > 0.083$ and $\mathcal{R}_4 < 0.062$. Removing the band makes every fixed order insufficient: $\mathcal{R}_k > 0.45$ persists for all fixed $k$, and a single sequence of pairs maintains gaps above $0.9$ while agreeing identically on a diverging number $k_L$ of windows (with $w_L$ prescribed and $k_L$ chosen in the construction). We keep this $0.075$ fixed-order benchmark strictly separate from the growing-order thresholds of Sec.~III: the certified bound $\mathcal{R}_k > 0.45$ places $0.075$ below the fixed-order plateau $A$, without locating $0.075$ relative to the conditional plateau $B_2$ introduced below.

\section{Equilibrium displacement and fixed-order decisions}

The evolved spin wave~\eqref{eq:reading} is translated by fluctuations of the spin-even conserved charges. Let $E(dv)$ be the spectral resolution of the compressed Euler velocity $\mathsf{V}$ on the invariant spatial covariance space, and for large auxiliary spin index $n$ let $q_n$ be the centered, mean-normalized physical derivative of the spin-$n/2$ transfer line (the interval pullback, auxiliary trace, and normalization are summarized in Sec.~V and detailed in Sec.~1 of~\cite{SM}). Define the equilibrium displacement kernel and variance scale
\begin{equation}
\begin{aligned}
b(u) &= \lim_{n\to\infty}\int (\mathbf{1}_{u+v>0}-\mathbf{1}_{u>0}) \\
     &\quad \times E(dv)\,q_n, \\
B &= \int \|b(u)\|^2\,du, \qquad \sigma_X = \sqrt{B\tau}.
\end{aligned}
\label{eq:kernel}
\end{equation}
Here $0 < B < \infty$; the thermal heat coefficient is $B/2$. Equation~\eqref{eq:kernel} is a convergent weighted spatial-norm equilibrium calibration rather than a finite-row truncation with a known rate.

Let $Z$ be standard real spatial white noise and $G$ an independent standard normal in the reference state. The static prediction target is
\begin{equation}
\begin{aligned}
F &= Z\bigl(\psi(G)\bigr), \\
\psi(g) &= \sqrt{\chi}\,f(\cdot+\sigma_X g).
\end{aligned}
\label{eq:target}
\end{equation}
Measurements of $Z$ probe initial spin on length $L$, while $G$ probes the initial even charge field $b(\cdot/\tau)/\sigma_X$ on length $L^2$ [Fig.~\ref{fig:windows}(a)]. Both scales enter~\eqref{eq:target} via the microscopic strong approximation of Ref.~\cite{Spin}, which tests directly against the evolved spin $Y_L$ itself; knowing only the Gaussian heat response to a linear spin source leaves the joint role of $(Z,G)$ in general selected preparations undetermined.

\emph{Bounded likelihood.}---For $0 < a \le 1$ and the full operator band $(1-a)\rho \le \Gamma \le (1+a)\rho$, the fixed-order exact minimax radius is
\begin{equation}
\mathcal{R}_k = a \inf_{P\in\mathcal{P}_k} \mathbf{E}|F-P|,
\label{eq:band}
\end{equation}
where $\mathcal{P}_k$ denotes polynomials of total degree at most $k$ in finitely many linear coordinates of $Z$ and $G$, counting the spin insertion. The estimator adds the measured change in a near-optimal polynomial to the reference mean. At every finite $k$, $\mathcal{R}_k > 0$, and $\mathcal{R}_k \to 0$ as $k \to \infty$. In the limiting monochromatic experiment at scaled frequency $\Omega/\sigma_X$, the required order exhibits a sharp transition at $k \sim \Omega^2/2$ for any fixed error strictly between $0$ and $a\sqrt{2/\pi}$ (Appendix and Sec.~6 of~\cite{SM}); mean-square truncation gives a different threshold.

\emph{Fixed-order total relative entropy.}---For $D(\Gamma\|\rho) \le C$ with $C>0$, set $j=\min(k,2)$. On a finite spin mesh, write $\psi$ for the projected vector and put $l(g)=u+vg$, omitting $v$ at $j=1$ and both terms at $j=0$. Then for every fixed $k \ge 0$,
\begin{equation}
\begin{aligned}
\mathcal{R}_k &= \lim_{\mathrm{mesh}}\inf_{t>0,\,u,\,v}
  \frac{1}{t}\Bigl(C \\
&\; + \log\mathbf{E}\exp\bigl(\|t\psi(G)-l(G)\|^2/2\bigr)\Bigr).
\end{aligned}
\label{eq:entropy}
\end{equation}
The predictor is the initial expectation of $Z(l(G))/t$, implemented on exact windows via local rank scores. Equations~\eqref{eq:band} and~\eqref{eq:entropy} hold at every fixed $0\le\beta<\infty$ for their respective classes. At $\beta=0$ and $k\ge 1$, imposing exact thermal mean energy leaves both formulas unchanged (Sec.~5 of~\cite{SM}); using the positive random-segment construction of Sec.~III and Part~W of~\cite{SM}, exact thermal mean energy $\Tr\Gamma H = \omega(H)$ also leaves Eqs.~\eqref{eq:band} and~\eqref{eq:entropy} unchanged at every fixed $\beta > 0$ (upgrading the equal-energy $\beta>0$ entropy construction in Sec.~4 of~\cite{SM}).

The order-two plateau in~\eqref{eq:entropy} reflects a scaling balance: a rare perturbation at fluctuation amplitude $R$ carrying probability mass $O(R^{-d})$ shifts a degree-$d$ moment by $O(1)$ while costing $O(R^{2-d})$ in relative entropy and $O(R^{1-d})$ in the mean of a linear-growth observable. For $d \ge 3$, all higher fixed-order moments can therefore be matched simultaneously at vanishing entropy and signal cost (Sec.~V and Secs.~2--5 of~\cite{SM}).

\emph{Intermediate tail threshold at $\beta=0$.}---At infinite temperature ($\beta=0$), write $\Gamma = \rho h$. For $p \ge 0$, $c>0$, and $A_{\Phi}=e^{2p+2}$, impose the convex tail budget
\begin{equation}
\begin{aligned}
w_p(u) &= \frac{\sqrt{u}}{\log^p(A_{\Phi}+u)}, \\
\Phi_p(x) &= \int_0^x \exp\bigl[c\,w_p(\log(e+t))\bigr]\,dt, \\
\omega\Phi_p(h) &\le D_0,\qquad D_0>\Phi_p(1).
\end{aligned}
\label{eq:intermediate}
\end{equation}
For the spin wave~\eqref{eq:reading}, a finite fixed order suffices at every fixed $\varepsilon > 0$ if and only if $p \le 1$. For $p > 1$, every nonzero smooth compact detector $f$ has a strictly positive error floor across all fixed orders, even though every fixed moment exists. The threshold $p=1$ governs whether moments determine the spin-weighted characteristic function of the displacement (Sec.~V and Sec.~7 of~\cite{SM}).

\emph{Fixed-order contrast: repulsive Bose gas.}---Before turning to growing window orders on the XXZ chain, we record for comparison the fixed-order problem for a bare real density wave in the repulsive Lieb--Liniger gas on a ring of integer circumference $L$ at fixed positive coupling $c$, inverse temperature $\beta$, and activity $z$. Read $Y=\sqrt{2/(\chi_g L)}\sum_i \cos(qx_i(t))$ at wave number $q=2\pi m/L>0$ in the scaling limit $Lq^2 \to b_0 > 0$ and $q^2 t = s > 0$, refining the record lists at fixed $b_0$ and then sending $b_0\to\infty$ (comparing with Euler-scale results~\cite{Release,WenEuler2026} and the microscopic spectral-line input~\cite{Gas}). Here the initial record consists of ordered limiting moments of clipped soft marked density harmonics and both quadratures of a calibrated density wave at fixed integer offsets from $m$ (Sec.~V and Sec.~8 of~\cite{SM}), rather than full spatial window matrices. Let $d\chi_g$ be the static density susceptibility measure ($\chi_g = \int d\chi_g$), $\gamma(k)$ the dressed crossing variance rate, and $Q_j(y) = \Pr\{\mathrm{Poisson}(y)\ge j\}$ ($Q_0=1$). As $b_0\to\infty$, the sharp fixed-order minimax radii are
\begin{equation}
\begin{aligned}
d_j^2 &= \frac{1}{\chi_g}\int Q_j\bigl(s\gamma(k)\bigr)\,d\chi_g(k), \\
\mathcal{R}_j^{\mathrm{band}} &= a\sqrt{2/\pi}\,d_j, \\
\mathcal{R}_j^{\mathrm{entropy}} &= \sqrt{2C}\,d_{\min(j,2)}.
\end{aligned}
\label{eq:gas}
\end{equation}
Unlike the XXZ spin wave, which undergoes one common translation and requires the full $L^1$ optimization~\eqref{eq:band}, the bare gas density quadrature averages over many displacement intervals whose mutual overlaps vanish as $b_0\to\infty$, making the Poisson tail bound sharp for absolute loss while keeping the order-two entropy plateau. Every finite order $j$ appears on a nontrivial tolerance interval in the band; $d_j^2 \sim s^j \int \gamma^j d\chi_g/(\chi_g j!)$ as $s\downarrow 0$, and $d_j^2 \to \chi_g^{-1}\int_{\gamma>u}d\chi_g$ as $s\to\infty$ with $j/s\to u$ at continuity points.

\section{Growing window order, noise, and sample cost for full matrices}

Equation~\eqref{eq:entropy} shows that under total relative entropy $D(\Gamma\|\rho)\le C$ alone, no fixed order $k$ can beat the order-two plateau on the easy-axis XXZ chain. We now allow the window order $k$ to grow with the wavelength $L$ at fixed $0\le\beta<\infty$, $J\ne 0$, $\Delta>1$, smooth compact $f$ ($\chi\|f\|_2^2=1$), $\tau>0$, and window width $w_L\to\infty$, $w_L=o(L)$. Two natural block counts govern the two physical scales [Fig.~\ref{fig:windows}(a)]:
\begin{equation}
n = \frac{L}{w_L}, \qquad m = \frac{L^2}{w_L}, \qquad 1 \ll n \ll m.
\tag{W1}\label{eq:W_scales}
\end{equation}
All results in this section rely on the published microscopic strong approximation~\cite{Spin} as input and hold with exact thermal total mean energy $\Tr\Gamma H = \omega(H)$ (as well as with equal mean energies) for arbitrary coherent preparations; full proofs are given in Part~W of~\cite{SM}.

\subsection{Static plateaus and all-budget strict separation}

On the Gaussian reference space $P$ of $(Z,G)$ in Eq.~\eqref{eq:target}, for any family $\mathcal{D}$ of initial real tests define the static minimax half-gap
\begin{align*}
R(\mathcal{D}) &= \frac{1}{2}\sup\bigl\{\mathbf{E}[(h_1-h_2)F] :\,
  D(h_i\|P)\le C, \\
&\qquad\qquad\quad \mathbf{E}[(h_1-h_2)T]=0\ \forall T\in\mathcal{D}\bigr\},
\end{align*}
taking the supremum over admissible probability densities $h_1,h_2$ even when not attained. Denote the total-degree plateaus from Eq.~\eqref{eq:entropy} by $A_j = R(\text{total degree}\le j)$ for $j=0,1,2$, writing $A \equiv A_2$. Because $Z$ lives on the shorter scale $L$ while $G$ lives on the longer scale $L^2$, an intermediate regime arises in which the entire central spin field $Z$ is resolved while the exterior driver $G$ is known only through low conditional moments. Define the conditional-driver plateaus and the hybrid cross plateau by
\begin{equation}
\begin{aligned}
B_j &= R\bigl(\{b(Z)G^l : 0\le l\le j,\ b\text{ bounded cylinder}\}\bigr), \\
A' &= R\bigl(\mathcal{D}_{B_0}\cup\mathcal{D}_{A}\bigr), \qquad j = 0,1,2.
\end{aligned}
\tag{W2}\label{eq:W_plateaus}
\end{equation}
In $B_j$, the two laws share the entire marginal of $Z$ and the first $j$ conditional raw moments of $G$ given $Z$ (which need not be thermal); $A'$ adds only the global linear cross $ZG$ to the full carrier law. By reflection $Z\mapsto -Z$ and averaging, all pure-$G$ moments match automatically when present, and $B_2 \le B_1 \le A' \le \min(A,B_0)$.

By convex duality on finite binned bounded payoffs and monotone limit passage (Part~W of~\cite{SM}), the conditional plateaus admit the exact single-budget formula
\begin{equation}
\begin{aligned}
B_j &= \inf_{t>0}\frac{C + \log\mathbf{E}_Z m_j(t,Z)}{t}, \\
m_j(t,Z) &= \inf_{d_0,\dots,d_j}\mathbf{E}_G\cosh\!\biggl(tF - \sum_{l=0}^j d_l G^l\biggr).
\end{aligned}
\tag{W3}\label{eq:W_Bj}
\end{equation}
Crucially, the expectation over $Z$ sits inside the logarithm because reflected carrier bins share one total entropy budget $C$. For $A'$ on a finite orthogonal spin projection $P_{\mathrm{fin}}$ with standard Gaussian coordinate vector $z$ and $F_{\mathrm{fin}}(z,G) = z\cdot P_{\mathrm{fin}}\psi(G)$, introducing a cross multiplier $v$ and setting $M_t(z) = \mathbf{E}_G\exp[t(F_{\mathrm{fin}}(z,G) - (v\cdot z)G)]$ and $H_t(z)=\sqrt{M_t(z)M_t(-z)}$ yields the penalized log-price $\log\mathbf{E}_Z H_t(Z)$ over symmetric spin marginals, with optimal odd subtraction $d_t(z)=\frac{1}{2}\log[M_t(z)/M_t(-z)]$. Because reflection $z\mapsto -z$ reverses the linear tilt in $G$, the two expectations inside $H_t$ do not share a common tilt (indeed, along $a \parallel \mathbf{E}[G\psi(G)]$ with $h(G)=\langle a,\psi(G)\rangle$, choosing $v > \mathrm{Var}(h)/(2\mathbf{E}[Gh])$ and $0<tv<1$ makes $\log H_t(z) < t^2 v^2 z^2/2$ for small nonzero $z$). Bounding $|F_{\mathrm{fin}}(z,G)|\le \|z\|$ separately in each expectation before integrating the Gaussian linear tilt yields the exact two-sided envelope
\begin{equation}
e^{t^2(v\cdot z)^2/2 - t\|z\|}
  \le M_t(\pm z),\, H_t(z)
  \le e^{t^2(v\cdot z)^2/2 + t\|z\|}.
\tag{W4}\label{eq:W_env}
\end{equation}
Integrating the lower envelope on $z = xv/\|v\| + y$ ($y\perp v$, $\|y\|\le 1$) shows that $t\|v\|\le 1$ is necessary for finiteness, while $t\|v\|<1$ is sufficient by the upper envelope (with any finite boundary value recovered as $\alpha t\uparrow t$ via H\"older's inequality $H_{\alpha t}\le H_t^\alpha \le 1+H_t$ and dominated convergence). In addition, $|d_t(z)|\le t\|z\|$, so after strict shrinkage of $t$ the Gaussian quadratic slack absorbs the linear growth and allows truncating and smoothing $d_t(z)$ into bounded continuous odd predictors.

\begin{theorem}[All-budget strict separation]
\label{thm:separation}
For every fixed $C>0$, every nonzero smooth compact real $f$ with $\chi\|f\|_2^2=1$, and every $\tau>0$,
\begin{equation}
0 < B_2 < B_1 < B_0 \qquad\text{and}\qquad B_2 \le B_1 \le A' < A.
\tag{W5}\label{eq:W_sep}
\end{equation}
In particular, $0 < B_2 < A$ holds without any small-budget assumption. As $C\downarrow 0$,
\begin{align*}
\frac{A^2}{2C} \longrightarrow \sum_{l\ge 2} a_l, \qquad
\frac{B_j^2}{2C} \longrightarrow \sum_{l>j} a_l,
\end{align*}
where $a_l = \chi\int |\widehat{f}(p)|^2 e^{-u(p)}\frac{u(p)^l}{l!}\,\frac{dp}{2\pi} > 0$ with $u(p) = p^2 B\tau$.
\end{theorem}

The separation $A'<A$ holds globally in $C$ without requiring an interior assumption on the infinite-dimensional minimizer, and it follows by comparing the two tilted marginals.

\begin{proof}[Proof of $A'<A$]
In Eq.~\eqref{eq:entropy} (extended to the full real Hilbert space by weak compactness and Fatou's lemma), Jensen's inequality bounds the objective below by $C/t + t D_2^2/2$, where $D_2^2 = 1-a_0-a_1 > 0$. Hence a minimizer $(t,u,v)$ exists with $t\in(0,\infty)$ and finite Hilbert norms $\|u\|,\|v\|$. Put $r(g) = t\psi(g) - u - vg$, and define the opposite Gibbs tilts $dQ_\pm/dP = e^{\pm Z(r(G))}/\mathbf{E}e^{\|r(G)\|^2/2}$. For any admissible $A'$ pair $(h_1,h_2)$, the priced moments cancel identically, so
\begin{align*}
D(h_1\|Q_+) + D(h_2\|Q_-) \le 2t\bigl(A - \tfrac{1}{2}\mathbf{E}[(h_1-h_2)F]\bigr).
\end{align*}
If $A' = A$, an almost maximizing $A'$ sequence therefore satisfies $D(h_1\|Q_+)+D(h_2\|Q_-)\to 0$. Since $h_1$ and $h_2$ have identical $Z$-marginals, Pinsker's inequality forces $Q_+$ and $Q_-$ to have the same $Z$-marginal. Under $Q_\pm$, the law of $Z$ is standard Gaussian translated by $\pm r(G)$, where $G$ is reweighted by $\propto e^{\|r(G)\|^2/2}$. Canceling the common Gaussian characteristic function on every finite-dimensional projection shows that the reweighted law of $r(G)$ must be symmetric about the origin.

Because $g\mapsto r(g)$ is continuous on $\mathbb{R}$, its image is a countable union of compact sets; symmetry of the reweighted law (whose density is strictly positive everywhere on $\mathbb{R}$) implies that for Lebesgue-almost every $g\in\mathbb{R}$ there exists $g'\in\mathbb{R}$ with $r(g')=-r(g)$, i.e.,
\begin{align*}
t\bigl(\psi(g) + \psi(g')\bigr) = 2u + v(g+g') \in \operatorname{span}\{u,v\}.
\end{align*}
However, since $f$ is nonzero and compactly supported, its Fourier transform is analytic and not identically zero, so translates $\psi(g_1),\dots,\psi(g_r)$ at distinct shifts are linearly independent for every $r$. Consequently, for any fixed vector $y$, the condition $t\psi(g)\in\operatorname{span}\{y,u,v\}$ has at most three solutions $g$. Removing finitely many endpoints and their at most finitely many partners still leaves three disjoint pairs $(g_1,g_1')$, $(g_2,g_2')$, $(g_3,g_3')$ of distinct shifts; their three sums $t(\psi(g_i)+\psi(g_i'))$ are linearly independent and hence cannot all lie in the at-most-two-dimensional space $\operatorname{span}\{u,v\}$. This contradiction proves $A' < A$.
\end{proof}

Positivity $B_2 > 0$ follows from bounded opposite driver perturbations orthogonal through degree two (as $a_3>0$), and $B_2 < B_1 < B_0$ follows from strict convexity of $m_j(t,Z)$ and the nonzero successive Hermite responses $a_l > 0$ at small carrier realizations (Part~W of~\cite{SM}); $B_0$ is not needed for the comparison with $A$.

\subsection{Two exact growing-order thresholds, noise, and copy laws}

We now state the exact growing-order classification for full complex $k$-window matrices on the XXZ chain, summarized in Table~\ref{tab:growth}.

\begin{theorem}[Exact two-threshold order law]
\label{thm:two_thresholds}
Fix $0\le\beta<\infty$, $J\ne 0$, $\Delta>1$, smooth compact real $f$ ($\chi\|f\|_2^2=1$), $\tau>0$, $C>0$, and $w_L\to\infty$ with $w_L=o(L)$. Set $n=L/w_L$ and $m=L^2/w_L$. Under $D(\Gamma\|\rho)\le C$ and exact thermal total mean energy $\Tr\Gamma H = \omega(H)$ (or equal mean energies), given exact full reduced density matrices on all unions of at most $k$ sliding windows of width at most $w_L$:
\begin{enumerate}
\item At $k=1$, the limiting exact minimax radius is $A_1$.
\item Throughout $2 \le k = o(\sqrt{n})$, the limiting exact minimax radius remains at the first plateau $A$.
\item Throughout $\sqrt{n} \ll k \ll \sqrt{m}$, the limiting exact minimax radius drops to the second plateau $B_2$.
\item Consequently, the least exact order $k$ achieving worst-case error at most a strict fixed tolerance $\varepsilon$ satisfies
\begin{equation}
k = \begin{cases}
\Theta(\sqrt{n}) = \Theta(\sqrt{L/w_L}), & B_2 < \varepsilon < A, \\
\Theta(\sqrt{m}) = \Theta(L/\sqrt{w_L}), & 0 < \varepsilon < B_2.
\end{cases}
\tag{W6}\label{eq:W_orders}
\end{equation}
\end{enumerate}
\end{theorem}

The two-step jump in Eq.~\eqref{eq:W_orders} directly reflects the two spatial scales of Eq.~\eqref{eq:target}: $\Theta(\sqrt{n})$ windows suffice to synthesize bounded carrier-bin coefficients across the entire central spin aperture of length $L$ while spending at most two additional windows on the exterior field $G$, lowering the error from $A$ to $B_2$; penetrating below $B_2$ requires resolving higher conditional moments of $G$ on the $L^2$ exterior aperture, which costs $\Theta(\sqrt{m})$ windows.

Below the last plateau $B_2$, introducing adversarial per-matrix noise or limiting the observer to fresh independent copies exposes an exponential sample-complexity barrier.

\begin{theorem}[High-accuracy noise and copy laws below $B_2$]
\label{thm:high_prec}
Under the hypotheses of Theorem~\ref{thm:two_thresholds}, fix any tolerance $0 < \varepsilon < B_2$.
\begin{enumerate}
\item \emph{Adversarial per-matrix trace-norm noise:} For $0 \le \delta \le \delta_0(\varepsilon) < 1$ (with the logarithmic term omitted at $\delta=0$), the least order $K(\varepsilon,\delta)$ satisfies
\begin{equation}
K(\varepsilon,\delta) \asymp \max\bigl\{\sqrt{m},\; m/\log(1/\delta)\bigr\}.
\tag{W7}\label{eq:W_noise}
\end{equation}
\item \emph{Adaptive fresh copies:} Allow each fresh copy an arbitrary union of at most $k$ windows (chosen before accessing the copy), an arbitrary joint POVM on that union, and classical adaptive feedback across copies, requiring error at most $\varepsilon$ with worst-case success at least $2/3$. There exist positive constants $c_0, C_0, C_1$ (depending on the fixed chain, $f$, $\tau$, $C$, and $\varepsilon$) such that:
\begin{itemize}
\item for $k < c_0\sqrt{m}$, no finite number of copies suffices;
\item for $C_0\sqrt{m} \le k \le m$, the minimum copy count $S$ satisfies
\begin{equation}
\log(1+S) \asymp \frac{m}{k};
\tag{W8}\label{eq:W_copies}
\end{equation}
\item for $k \ge C_1 m$, $S = O_\varepsilon(1)$.
\end{itemize}
\end{enumerate}
\end{theorem}

In particular, operating at $k=\lceil c\sqrt{m}\rceil$ for fixed $c>C_0$ requires exponentially many copies $\exp(\Theta(\sqrt{m}))$ and exponentially fine per-matrix precision $\exp(-\Theta(\sqrt{m}))$, whereas achieving polynomial copy cost in $L$ requires expanding the window order all the way to $k \asymp m/\log m$. By contrast, a fixed number of bounded collective channels covering the full apertures needs only $O_\varepsilon(1)$ copies. Theorems~\ref{thm:two_thresholds} and~\ref{thm:high_prec} determine asymptotic orders up to tolerance-dependent constants; equality at the plateaus $A$ and $B_2$, the constant-factor crossover, the intermediate precision/copy diagram for $B_2 < \varepsilon < A$, and prescribed algebraic rates of shrinking tolerance $\varepsilon\to 0$ remain open.

Under an operator likelihood band a fixed order already permits polynomial sampling.

\begin{proposition}[Polynomial sampling under a likelihood band]
\label{prop:band_poly}
Fix $0\le\beta<\infty$, $0<a\le 1$, and impose $(1-a)\rho\le\Gamma\le(1+a)\rho$ (alone or intersected with $D(\Gamma\|\rho)\le C$). For every fixed $\varepsilon>0$, a finite order $k$ suffices. Moreover, a fixed separated initial polynomial of bidegree $(d_c,d_o)$ (central spin degree $d_c$, exterior charge degree $d_o$) can be estimated to fixed accuracy for $k\ge d_c+d_o$ from $k$-window accesses with per-matrix noise amplification at most
\begin{equation}
C_{d_c,d_o,\varepsilon}\,
  \max\bigl(1,\, n/k\bigr)^{d_c/2}
  \max\bigl(1,\, m/k\bigr)^{d_o/2}
\tag{W9}\label{eq:W_band_cost}
\end{equation}
and adaptive copy count at most a constant times its square, which is polynomial in $L$ even at fixed $k$. For the exchangeable histogram pairs with a positive reference floor in Part~W, matching a downward-closed list of bidegrees eliminates the corresponding sectors. A surviving sector $(d_c,d_o)$ retains at most the fraction $\min(1,k/n)^{d_c}\min(1,k/m)^{d_o}$ of its squared norm up to fixed factors for the group sizes. The sum of retained squared norms bounds the one-copy relative entropy up to a constant. (Equation~\eqref{eq:W_band_cost} prices a fixed separated bidegree; a sharp two-scale band decision requires optimizing the sufficient downward-closed list in the appropriate loss norm.)
\end{proposition}

\begin{table*}[t]
\caption{Full complex $k$-window matrices on the easy-axis XXZ chain ($0\le\beta<\infty$, $w_L\to\infty$, $w_L=o(L)$, $n=L/w_L$, $m=L^2/w_L$, exact thermal mean energy). All asymptotic orders hold up to tolerance-dependent constants.}
\label{tab:growth}
\small\setlength{\tabcolsep}{3pt}\begin{ruledtabular}
\begin{tabular}{llll}
Class \& tolerance regime & Exact order $k$ & Matrix noise & Adaptive copy cost $S$ \\
\hline
Band, with or without entropy & $O_\varepsilon(1)$ & Amplification:~\eqref{eq:W_band_cost} & Polynomial in $n,m$ \\
Entropy $D\le C$, $B_2<\varepsilon<A$ & $\Theta(\sqrt{n})$ & Open\footnotemark[1] & Open\footnotemark[1] \\
Entropy $D\le C$, $0<\varepsilon<B_2$ & $\Theta(\sqrt{m})$ & $\asymp\max\{\sqrt{m},\,m/\log(1/\delta)\}$ & $\log(1+S)\asymp m/k$\footnotemark[2] \\
\end{tabular}
\end{ruledtabular}
\footnotetext[1]{The intermediate precision and copy diagram for $B_2<\varepsilon<A$, equality at $A$ or $B_2$, and leading exponential constants remain open.}
\footnotetext[2]{Valid for $C_0\sqrt{m}\le k\le m$; for $k<c_0\sqrt{m}$, no finite number of copies suffices, and for $k\ge C_1 m$, $S=O_\varepsilon(1)$.}
\end{table*}

\subsection{Proof of the growing-order bounds}

Three technical ingredients drive Theorems~\ref{thm:two_thresholds}--\ref{thm:high_prec} and Proposition~\ref{prop:band_poly} at arbitrary finite temperature (Part~W of~\cite{SM}).

\emph{1. Positive random-segment decomposition of 1D Gibbs states.}---At $\beta>0$, restoring Gibbs boundary correlations across a growing number of active blocks would incur an extensive entropy penalty, while a naive reset of fixed success probability $p$ attenuates a degree-$d$ score by $p^d$. We bypass both obstacles by inverting the bond-deletion expansion \emph{before} normalization. Let $E$ be any set of eligible bonds on a finite open chain $\Lambda$, and for an interval $J$ write $G_J = e^{-\beta H_J}$ and $G_{J,A} = \bigotimes_{K\in J\setminus A} G_K$ for $A\subset E\cap J$. Define
\begin{equation}
\begin{aligned}
R_J &= \sum_{A\subset E\cap J} (-p)^{|A|} G_{J,A}, \\
G_\Lambda &= \sum_{S\subset E} p^{|S|}\bigotimes_{J\in\Lambda\setminus S} R_J.
\end{aligned}
\tag{W10}\label{eq:W_segments}
\end{equation}
The second equality is an exact alternating binomial identity, and summing over $S\supset B$ gives exact cut inclusion probabilities $\Pr(S\supset B) = p^{|B|}\Tr G_{\Lambda,B}/\Tr G_\Lambda$. To prove $R_J > 0$ for small $p=p(\beta,J,\Delta)>0$, write $G_J^{-1/2} G_{J,A} G_J^{-1/2} = V_A V_A^*$ with $V_A(s) = e^{sH_J}e^{-s(H_J-\sum_{i\in A} B_i)}$ at $s=\beta/2$. Expanding nested commutators assigns each selected bond $i\in A$ its maximal shell radius $r_i$ in either ordered exponential with norm bound $\prod_{i\in A} C'_a e^{-a r_i}$ (without a factorial in $|A|$) and exact factorization across disjoint support hulls. Grouping overlapping hulls into connected weights $W_I$ and writing the prefix partition sums $Z_j = Z_{j-1} + \sum_{l=1}^j W_{[j-l+1,j]} Z_{j-l}$ yields $\|Z_j Z_{j-1}^{-1}-1\|\le\eta < 1$ uniformly in $j$ for small $p$, keeping $Z = G_J^{-1/2}R_J G_J^{-1/2}$ invertible along the path from $0$ to $p$ and hence positive definite.

Place two thin guards of $H$ separated candidate bonds near the ends of each deterministic active block, separated from neighboring blocks by $w_L$ unused sites. By clustering and localized imaginary-time generators, each guard fails with probability at most $C_\beta/H$, independent of the total number of blocks. Conditional on the cut set $S$, every block with a cut in both guards yields a retained segment containing its full core and at most $2H$ failed candidates near its ends, independent across distinct blocks. Writing $\sigma = G_J/\Tr G_J$, $r = R_J/\Tr R_J$, $W = \sigma^{-1/2} r \sigma^{-1/2}$, and $T = \sqrt{\sigma}\sqrt{W}$ (so $TT^* = r$), randomized spectral rank quantization of the core observable under $T^*T$ defines a positive label-preparation channel $y \mapsto T E(dy) T^*/d\gamma(y)$ whose average is $TT^* = r$ (since $\Tr T E(dy) T^* = \Tr T^*T E(dy)$) and whose prepared core expectation matches the independent standard normal label with arbitrarily small variance loss at large fixed $H$ and block-to-gap ratio. Every union of $k$ sliding windows touches at most $k$ labels, preserving the exact Gibbs reference $\rho$, any likelihood band, and classical relative entropy by data processing.

Applying Eq.~\eqref{eq:W_segments} around $N_d$ remote disjoint dimers outside the light cone (making only each dimer's two exterior bonds eligible) likewise delivers exact thermal mean energy at all $0\le\beta<\infty$: replacing successful isolated dimer states $s_{\mathrm{dim}}$ by $s_{\mathrm{dim}} + c \varepsilon_i h_i$ ($\varepsilon_i \in \{\pm 1\}$ fair signs) leaves every one-site marginal unchanged and gives energy slope $c\Tr h_i^2$; biasing the joint sign law by $1 \pm a_0 \sgn(\sum_{i=1}^{N_d}\varepsilon_i)$ shifts the energy by $\pm\Omega(\sqrt{N_d})$ at bounded entropy and band margin, and mixing the required side with vanishing weight into a spin-flip-symmetrized witness pair hits $\Tr\Gamma H = \omega(H)$ exactly in the volume-first limit.

\emph{2. Upper estimators: squared-Fej\'er synthesis and Bernoulli thinning.}---To achieve $B_2$ at $k = O(\sqrt{n})$ windows, partition the chain into $w_L$-cells separated by gaps $\lfloor\sqrt{w_L}\rfloor$ and map each cell score to its symmetrically clipped randomized normal rank $X_i$. By exponential clustering~\cite{Mix}, conditional Hoeffding and H\"older bounds certify the sub-Gaussian proxy $\log\mathbf{E}_\rho e^{t\sum a_i X_i}\le (1+o_{w_L}(1))t^2/2$ for normalized weights uniformly in cell count (Sec.~V and Part~W of~\cite{SM}). On each binned carrier coordinate of range $R_{\mathrm{clip}} = O(\sqrt{n})$, writing $x = R_{\mathrm{clip}}\cos\theta$ and convolving the smooth periodic extension of each bounded bin weight in Eq.~\eqref{eq:W_Bj} with the normalized squared Fej\'er kernel of order $l$ produces a degree-$2l$ polynomial with uniform error $O(R_{\mathrm{clip}}/l)$. Taking $l \asymp \sqrt{n}$ uniformly approximates the carrier weights across the entire clipped range while spending at most two additional exterior windows for $1, G, G^2$, reaching $B_2 + o(1)$.

Below $B_2$, approximate the clipped target on the commuting decoded cell ranks by a finite real Fourier sum of bounded absolute coefficient weight (fixing the output clip before the Fourier approximation). Each frequency across both apertures is a product $\prod_{i=1}^J U_i$ on disjoint windows with $J \le C m$, $a_i = \|U_i - 1\|$, and $\sum_{i=1}^J a_i^2 \le C$. For $k < 4J$, set $p = k/(4J)$, $b_i = \sqrt{1+a_i^2/p^2}$, and $H_0 = \prod_{i=1}^J (1-p+p b_i) \le e^{C/(2p)} = e^{O(m/k)}$. Include each factor independently with probability $p b_i/(1-p+p b_i)$, multiply each selected factor by $b_i^{-1}[1+(U_i-1)/p]$, multiply the result by $H_0$, and return zero if more than $k$ factors are selected. Before truncation, the mean equals $\prod_i U_i$ and the norm is at most $H_0$; the mean count is at most $Jp + \sum_i a_i \le k/2$ for $k/\sqrt{m}$ large enough, so the discarded norm tail is at most $H_0 e^{-ck}$, vanishing for $k \ge C_0\sqrt{m}$. Taking the Hermitian part of a sampled term produces a single $k$-window observable of norm $e^{O(m/k)}$, yielding both the trace-norm error bound $e^{O(m/k)}\delta$ in Eq.~\eqref{eq:W_noise} and the copy bound $\log(1+S) = O(m/k)$ in Eq.~\eqref{eq:W_copies} by Hoeffding concentration.

For Proposition~\ref{prop:band_poly} under a likelihood band, each leg of a separated bidegree-$(d_c,d_o)$ polynomial draws $l \le c m_i$ cells with replacement proportional to absolute weight, randomly converts each bounded cell outcome to a $\pm 1$ sign with that normalized conditional mean (fresh randomness on repeats), and scales the odd-$l$ majority by its slope $g_l'(0)\asymp\sqrt{l}$, achieving norm $O(\sqrt{m_i/l})$ and $O(l/m_i)$ bias; allocating fixed shares of $k$ across legs proves Eq.~\eqref{eq:W_band_cost}.

\emph{3. Lower bounds: Chebyshev sign interpolation.}---Fix a strict margin below $A$ or $B_2$. On the lossless label channel, replace the bounded matched likelihood difference in reference $L^2$ by a finite sum of degree-$d$ ($d\ge 3$) separated group products
\begin{equation}
P = b_0 \prod_{i=1}^d \biggl(M_i^{-1/2}\sum_{l=1}^{M_i} X_{il}\biggr),
\tag{W11}\label{eq:W_prod}
\end{equation}
where each $X_{il}$ is centered, clipped to $|X_{il}|\le H$, with variance $\le 1$; here $b_0=1$ and $M_* = \min_i M_i \asymp n$ for $A$, while $b_0$ is a carrier-bin indicator and $M_* \asymp m$ for $B_2$. Introducing independent fair signs $\sigma_1,\dots,\sigma_d\in\{\pm 1\}$, form
\begin{align*}
D(z) = b_0 z^{-d}\,\mathbf{E}_\sigma\biggl[
  \biggl(\prod_{i=1}^d \sigma_i\biggr)
  \prod_{i=1}^d\prod_{l=1}^{M_i}\Bigl(1 + \frac{z\sigma_i X_{il}}{\sqrt{M_i}}\Bigr)
\biggr].
\end{align*}
Only nonnegative even powers of $z$ survive, with constant term $D(0) = P$. Restricted to any $q$ active exterior marks ($q\ge d+2$), $D(z)$ is a polynomial in $z^2$ of degree at most $\lfloor(q-d)/2\rfloor$ (vanishing for $q<d$). Choose $A_*$ large fixed and $D_*\ge 4A_*$ with $H D_* q \le \sqrt{M_*}/2$ (preserving positivity of every factor), and interpolate $z^2=0$ from the Chebyshev extrema on $[A_*^2,(D_* q)^2]$. Because the Lagrange weights at $z^2=0$ alternate in sign, their absolute sum is bounded by $\cosh(q\operatorname{atanh}(A_*/(D_* q)))\le 2$. Splitting the interpolant by sign into the two preparations cancels every $q$-label marginal identically while incurring total mass $O(A_*^{-d})$, weighted entropy $O(A_*^{2-d})$, and signal shift $O(A_*^{1-d})$, all vanishing at large $A_*$ since $d\ge 3$.

Taking $q \asymp c\sqrt{M_*}$ proves exact impossibility throughout $k < c_0\sqrt{n}$ (below $A$) and $k < c_0\sqrt{m}$ (below $B_2$). For $k \ge C_0\sqrt{m}$ below $B_2$, taking $q = \lfloor a m / k \rfloor$ cancels all subsets up to size $q$; distinct surviving subsets of centered labels are orthogonal before applying the physical channel, bounding the reduced difference in classical $L^1$ norm (and hence the quantum full-matrix trace norm, with no Hilbert-space dimension factor) by
\begin{align*}
&2 A_*^{-d}\biggl[\sum_{r>q}\binom{k}{r}\Bigl(\frac{D_*^2 q^2}{m}\Bigr)^r\biggr]^{1/2} \\
&\qquad \le 2 A_*^{-d}\biggl[\sum_{r>q}\Bigl(\frac{e k D_*^2 q}{m}\Bigr)^r\biggr]^{1/2},
\end{align*}
which is $O(e^{-c m/k})$ once $a < (4e D_*^2)^{-1}$. The shared midpoint defeats any adversarial trace-norm error $\delta \ge C e^{-c m/k}$ (proving Eq.~\eqref{eq:W_noise}), and telescoping conditional transcript laws across $S$ adaptive copies yields total variation at most $C S e^{-c m/k}$, requiring $\log(1+S) \ge c' m/k$ for success $2/3$ (proving Eq.~\eqref{eq:W_copies}).

\section{Real vs.\ complex local measurements of the time-even spin wave}

We now remove the cap on the number of intervals altogether. On every fresh copy, the observer may choose an arbitrary partition of the chain into \emph{unlimited} disjoint intervals of length at most $w$ sites, perform one local POVM per interval, and apply unrestricted classical processing and adaptive feedback across copies. The complex and real instruments share this exact same block geometry and differ in only one constraint: whether the local effects on each interval may be arbitrary complex positive operators or must be \emph{real symmetric in the sitewise $S^z$ product basis}.

Here we uncover a sharp physical and operational separation on the \emph{same time-even spin wave} at positive temperature: even though a correlated thermal background breaks the local real obstruction in exact expectation records, finite copy budgets and per-product precision obey an exponential separation everywhere below a sharp static threshold $R_{\mathrm{dir}}>0$, collapsing to constant copy cost immediately above $R_{\mathrm{dir}}$. Full technical details appear in Parts~R and~T of~\cite{SM}.

\subsection{Time-even wave, conjugation decomposition, and direct radius}

Let $K$ denote complex conjugation in the sitewise $S^z$ product basis. The XXZ Hamiltonian $H$ and reference Gibbs state $\rho$ are real ($KHK=H$, $K\rho K=\rho$), while $K\alpha_t(A)K = \alpha_{-t}(KAK)$. Keeping the original single-time thermal normalization $\chi\|f\|_2^2 = 1$, form the forward and backward waves $Y_\pm = \alpha_{\pm L^2\tau} Z_L(f)$ and their unrenormalized time-even and time-odd combinations
\begin{equation}
Y_e = \frac{1}{2}(Y_+ + Y_-), \qquad Y_o = \frac{1}{2}(Y_+ - Y_-).
\tag{R1}\label{eq:R_Ye}
\end{equation}
Because $K Y_+ K = Y_-$, the time-even wave $Y_e$ is $K$-even (real symmetric), whereas $Y_o$ is $K$-odd (imaginary Hermitian).

To see how $K$ acts on the initial displacement kernel~\eqref{eq:kernel}, note that the auxiliary transfer gate satisfies $\overline{L_n(u)} = L_n(-u)$ at real $u$, making the centered physical charge $q_n$ real ($K q_n = q_n$). Meanwhile $K$ reverses the current of any real density and reverses the compressed Euler velocity: $K E(dv) K = E(-dv)$ (Part~R of~\cite{SM}). For every nonzero velocity $v\ne 0$, the forward crossing mask $\mathbf{1}_{u+v>0}-\mathbf{1}_{u>0}$ and the backward mask $\mathbf{1}_{u-v>0}-\mathbf{1}_{u>0}$ have disjoint interiors (zero product a.e.\ in $u$), and $v=0$ carries zero weight. By spectral orthogonality and convergence in the spatial covariance norm (where the half-density commutator estimate makes the Gibbs pairing real on Hermitian vectors), the limiting forward and backward displacements $X_+$ and $X_-$ are \emph{orthogonal} centered Gaussians of variance $\sigma_X^2 = B\tau$ each. Decomposing
\begin{align*}
X_\pm = U \pm V, \qquad U = \frac{X_+ + X_-}{2}, \quad V = \frac{X_+ - X_-}{2},
\end{align*}
yields independent centered Gaussian variables $U, V \sim N(0, B\tau/2)$, both independent of the central spin white noise $Z$. Crucially, $U$ is generated by real symmetric ($K$-even) initial densities, whereas $V$ is a real-valued classical Gaussian coordinate representing an \emph{imaginary Hermitian} ($K$-odd) initial operator sum; $K$ fixes $(Z,U)$ and sends $V\mapsto -V$. Writing $S(d) = \sqrt{\chi}\,Z(f(\cdot+d))$, the joint static representatives of $Y_\pm, Y_e, Y_o$ are
\begin{align*}
F_\pm &= S(U\pm V), \\
F_e &= \frac{F_+ + F_-}{2}, \qquad F_o = \frac{F_+ - F_-}{2}.
\end{align*}

\emph{Two-patch dynamical witness.}---Although $Y_e$ is itself real symmetric, it genuinely depends on pairs of imaginary initial fluctuations from $V$. Select two separated spatial patches of positive $V$-mass on the same exterior half-line, bounded away from zero, and normalize their restricted $V$ increments to independent standard normals $T_1, T_2$ with $c_i = \mathbf{E}[T_i V] > 0$. By Gaussian integration by parts, with $C_f(d) = \chi\int f(x) f(x+d)\,dx$,
\begin{equation}
\begin{aligned}
\mathbf{E}\bigl[S(0)\,T_1 T_2 F_e\bigr]
  &= c_1 c_2\,\mathbf{E}[C_f''(U+V)] \\
  &= -c_1 c_2\,\chi\int k^2 |\widehat{f}(k)|^2 e^{-B\tau k^2/2}\,\frac{dk}{2\pi} < 0.
\end{aligned}
\tag{R2}\label{eq:R_twopatch}
\end{equation}
Both minus signs from the backward wave $S(U-V)$ multiply to $+1$, so the two time directions reinforce rather than cancel for \emph{every} nonzero smooth compact $f$ and every $\tau>0$. By contrast, a single $T_1$ tests $Y_o$ and has zero overlap with $Y_e$, while replacing $V$ by a fresh independent normal erases~\eqref{eq:R_twopatch}.

\emph{Visible algebras and positive-time vs.\ time-even contrast.}---Define three nested initial $\sigma$-algebras:
\begin{itemize}
\item $\mathcal{D} = \sigma(Z,U)$: all direct $K$-even coordinates;
\item $\mathcal{G} = \sigma(Z,U,|V|)$: all invariants of a single simultaneous $K$ reversal (globally real information at one clock);
\item $\mathcal{P} = \sigma(Z,U,V)$: all initial coordinates.
\end{itemize}
For any target $F\in\{F_+,F_-,F_e,F_o\}$ and any budget class (likelihood band $0<a\le 1$, entropy $D\le C$, or their intersection), define the static minimax prediction radius given $\mathcal{A}\in\{\mathcal{D},\mathcal{G},\mathcal{P}\}$ by
\begin{equation}
\begin{aligned}
R(F;\mathcal{A}) = \frac{1}{2}\sup\bigl\{\mathbf{E}[(h_1-h_2)F] :\,
  &h_i\text{ admissible}, \\
  &\mathbf{E}[h_1-h_2\mid\mathcal{A}]=0\bigr\}.
\end{aligned}
\tag{R3}\label{eq:R_primal}
\end{equation}
In the band alone, $R(F;\mathcal{A}) = a\,\mathbf{E}|F - \med(F\mid\mathcal{A})|$ (implemented for any score $P$ via the centered estimator $\omega(Y)+\Tr[(\Gamma-\rho)P]$); in the entropy class alone, writing $M_\pm(u) = \mathbf{E}[e^{\pm u F}\mid\mathcal{A}]$,
\begin{equation}
R(F;\mathcal{A}) = \inf_{u>0}\frac{C + \log\mathbf{E}\sqrt{M_+(u)M_-(u)}}{u},
\tag{R4}\label{eq:R_ent}
\end{equation}
where the common visible marginal in~\eqref{eq:R_primal} need not be thermal (Part~R of~\cite{SM}).

Equations~\eqref{eq:R_primal}--\eqref{eq:R_ent} sharply distinguish the positive-time wave $Y_+$ from the time-even wave $Y_e$:
\begin{itemize}
\item \emph{Time-odd wave $Y_o$:} $F_o$ is $K$-odd, so its conditional law is symmetric given $\mathcal{G}$; even all globally real observables leave $Y_o$ completely unpredicted (optimal score zero).
\item \emph{Positive-time wave $Y_+$:} $F_+$ contains the nonzero odd component $F_o$. Even under all globally real measurements ($\mathcal{G}$), $Y_+$ retains a strictly positive global real error floor $R(F_+;\mathcal{G}) > 0$:
\begin{equation}
\begin{aligned}
R_a(F_+;\mathcal{G}) &= a\,\mathbf{E}_V\sqrt{(1 - C_f(2V))/\pi} > 0, \\
R_C(F_+;\mathcal{G}) &= \inf_{u>0}\frac{1}{u}\Bigl(C \\
&\quad + \log\mathbf{E}_V e^{u^2(1-C_f(2V))/4}\Bigr) > 0.
\end{aligned}
\tag{R5}\label{eq:R_global_plus}
\end{equation}
\item \emph{Time-even wave $Y_e$:} Because $F_e$ is $K$-even, globally real measurements predict it completely: $R(F_e;\mathcal{G}) = 0$. Yet under direct real fields $\mathcal{D} = \sigma(Z,U)$, the two-patch witness~\eqref{eq:R_twopatch} forces the \emph{direct real prediction radius}
\begin{align*}
R_{\mathrm{dir}} \equiv R(F_e;\mathcal{D}) > 0
\end{align*}
to be strictly positive for every nonzero smooth compact $f$, every $\tau>0$, and every positive band, entropy, or intersection budget.
\end{itemize}
Focusing on $Y_e$ therefore removes global real impossibility entirely: any gap between real and complex local measurements on $Y_e$ is purely an effect of \emph{spatial locality} combined with real local effects.

\subsection{Exact records, Hardy--Wootters holism, and the sharp copy-cost theorem}

For a collective measurement on two copies even real effects can access the tensor square of the imaginary part~\cite{Gil}. We allow only classical feedback between copies. In real-vector-space quantum theory, Hardy and Wootters~\cite{HW} (Sec.~4.4, Eqs.~(44)--(46)) showed that local real measurements fail to be tomographically complete (``limited holism''): two bipartite states differing by a tensor product of two imaginary antisymmetric matrices such as $Y\otimes Y$ produce identical statistics under all local real observables and require \emph{bilocal} (joint two-party) real measurements to distinguish. On our spin chain, the exact algebraic rule for disjoint width-$w$ real blocks takes a simple Pauli-string form (Part~R of~\cite{SM}): a Pauli string belongs to the linear span of tensor products of real symmetric operators on disjoint width-$w$ intervals if and only if it contains an even number of Pauli-$Y$ sites and each consecutive pair $(1,2),(3,4),\dots$ fits inside a single interval of length at most $w$. A pair of $Y$ operators separated by distance $\asymp L^2$, as in the two-patch witness~\eqref{eq:R_twopatch}, fails this algebraic test whenever $w = o(L^2)$.

At \emph{infinite temperature} ($\beta=0$), where the reference state is tracial and $\omega(Y_x Y_{x+1})=0$, this algebraic obstruction translates directly into an exact-record impossibility: for every diverging width $w\to\infty$ with $w=o(L^2)$, exact expectations of all disjoint width-$w$ real products recover only $\mathcal{D}$, leaving the strict exact-record floor $R_{\mathrm{dir}}>0$ on $Y_e$ (and requiring infinitely many copies $S_{\mathbb{R}}=\infty$ for every fixed $0<\varepsilon<R_{\mathrm{dir}}$, while $S_{\mathbb{C}}=\Theta(1)$ already suffices for $w=o(L)$).

At \emph{positive inverse temperature} ($0<\beta<\infty$), however, the correlated Gibbs background alters the exact-record picture qualitatively. Indeed, the bulk nearest-neighbor $YY$ expectation $m_{YY} = \omega(Y_x Y_{x+1})$ is strictly nonzero with $\sgn(m_{YY}) = -\sgn(J)$. To prove this directly, vary the transverse coupling $x$ in $H(x) = \sum_i[x(S_i^x S_{i+1}^x + S_i^y S_{i+1}^y) + J\Delta z_i z_{i+1}]$: the log-partition function $\phi(x)=\log\Tr e^{-\beta H(x)}$ is even (by the alternating $z$ half-turn) and convex in $x$. Pinching into the $z$ basis on every third site averages unitary conjugates, so it can only lower $\phi(x)$; at $x=0$ pinching is exact, whereas at $x\ne 0$ the decoupled intermediate dimers gain a strictly positive trace-exponential factor on their antiparallel block (where the off-diagonal coupling is $x/2$), making $\phi(x)-\phi(0)$ extensive. Convexity then forces $\sgn(J)\phi'(J)>0$, where $\phi'(J) = -\frac{\beta}{2}\sum_i \omega(Y_i Y_{i+1})$ by axial symmetry, and bulk locality~\cite{Mix} (Prop.~7.1 and Rem.~7.2) yields $|m_{YY}|>0$.

Because $m_{YY}\ne 0$, once $w \ge C_\beta \log L$, a thermal relay across gaps between signal cells transmits $Y$-parity across distance $L^2$ by changing block partitions across terms in a linear combination of exact real product expectations (Table~\ref{tab:real_vs_complex}). Thus \emph{exact} real records at $w\ge C_\beta\log L$ recover the full global real algebra $\mathcal{G}$ and predict $Y_e$ with asymptotically vanishing error!

\begin{table*}[t]
\caption{Unlimited disjoint width-$w$ blocks on the easy-axis XXZ chain ($J\ne 0$, $\Delta>1$, exact thermal total mean energy). Here $R_{\mathrm{dir}} = R(F_e;\mathcal{D}) > 0$ is the direct real prediction radius of $Y_e=(Y_++Y_-)/2$, while $R(F_+;\mathcal{G}) > 0$ is the global real error floor of the positive-time wave $Y_+$.}
\label{tab:real_vs_complex}
\small\setlength{\tabcolsep}{3pt}\begin{ruledtabular}
\begin{tabular}{lllll}
Instrument and regime & Data & Error & Copies below $R_{\mathrm{dir}}$ & Above \\
\hline
Real, $\beta=0$, $w\to\infty$, $w=o(L^2)$ & $\mathcal{D}$ & $R_{\mathrm{dir}}>0$ & $\infty$ & $O_\varepsilon(1)$ \\
Real, $\beta>0$, $C_\beta\log L\le w=o(L)$ & $\mathcal{G}$ & $0$ & $\log S_{\mathbb{R}}=\Theta(L^2/w)$\footnotemark[1] & $O_\varepsilon(1)$ \\
Global real tests & $\mathcal{G}$ & $0$\footnotemark[2] & --- & --- \\
Complex, $1\ll w\ll L$ & $\mathcal{P}$ & $0$\footnotemark[3] & $S_{\mathbb{C}}=\Theta(1)$ & $O_\varepsilon(1)$ \\
\end{tabular}
\end{ruledtabular}
\footnotetext[1]{Per-product adversarial precision likewise obeys $\log(1/\delta_*)=\Theta(L^2/w)$ for $0<\varepsilon<R_{\mathrm{dir}}$; equality at $\varepsilon=R_{\mathrm{dir}}$ and leading exponential constants remain open.}
\footnotetext[2]{On the positive-time wave $Y_+$, global real tests still leave $R(F_+;\mathcal{G})>0$ [Eq.~\eqref{eq:R_global_plus}]; the time-odd wave $Y_o$ is completely invisible.}
\footnotetext[3]{Complex local blocks also predict $Y_+$ and $Y_o$ to any fixed accuracy in $O_\varepsilon(1)$ copies.}
\end{table*}

The cost of exploiting this recovery changes exponentially at the direct real prediction radius $R_{\mathrm{dir}}$\ifrelayfig{~[Fig.~\ref{fig:relay}(b)]}{}.

\begin{theorem}[Sharp copy and precision separation for $Y_e$]
\label{thm:relay}
Fix $0<\beta<\infty$, $J\ne 0$, $\Delta>1$, a real smooth compact packet $f$ ($\chi\|f\|_2^2=1$), and $\tau>0$. Impose exact thermal total mean energy $\Tr\Gamma H = \omega(H)$ together with a fixed positive total relative-entropy budget $C$, a two-sided likelihood band of fixed amplitude $0<a\le 1$, or their intersection. Let $C_\beta\log L \le w = o(L)$ for a sufficiently large constant $C_\beta$ depending only on the Hamiltonian and $\beta$, and let $R_{\mathrm{dir}} = R(F_e;\mathcal{D}) > 0$ be the direct real prediction radius~\eqref{eq:R_primal} of the time-even spin wave $Y_e = (Y_+ + Y_-)/2$.

Grant both instruments an arbitrary collection of disjoint intervals of at most $w$ sites per fresh copy, one local POVM per interval, and unrestricted classical processing and adaptive feedback across copies, differing only in whether the local effects are real symmetric in the $S^z$ basis or complex. Let $S_{\mathbb{R}}, S_{\mathbb{C}}$ be the respective minimum copy counts for worst-case absolute error at most $\varepsilon$ with success probability at least $2/3$, and let $\delta_*$ be the supremal tolerable adversarial additive error on \emph{each} expectation of a product of disjoint real symmetric contractions given the full such record.
\begin{enumerate}
\item \emph{Below the direct radius:} For every fixed $0 < \varepsilon < R_{\mathrm{dir}}$,
\begin{equation}
\begin{aligned}
S_{\mathbb{C}} &= \Theta(1), \qquad
\log S_{\mathbb{R}} = \Theta\Bigl(\frac{L^2}{w}\Bigr), \\
\log\frac{1}{\delta_*} &= \Theta\Bigl(\frac{L^2}{w}\Bigr).
\end{aligned}
\tag{T1}\label{eq:T_sharp}
\end{equation}
\item \emph{Above the direct radius:} For every fixed $\varepsilon > R_{\mathrm{dir}}$, already
\begin{align*}
S_{\mathbb{R}} = O_\varepsilon(1) \qquad\text{and}\qquad S_{\mathbb{C}} = O_\varepsilon(1).
\end{align*}
\item \emph{Exact records:} Both exact real records and exact complex records yield asymptotically vanishing prediction error on $Y_e$.
\end{enumerate}
Equality at $\varepsilon = R_{\mathrm{dir}}$ and the exact leading exponential constants remain open.
\end{theorem}

\ifrelayfig{%
\begin{figure*}[t]
\includegraphics[width=\textwidth]{assets/Relay.pdf}
\caption{(a)~Stopped bond vote in a reserved gap between signal cells: disjoint fixed-spaced Pauli bonds $B_i=\sgn(m_{YY})Y_{x_i}Y_{x_i+1}$ carry a real symmetric prefix-survival projection $P_i=\mathbf{1}\{\max_{0\le j<i}|S_j|<r\}$ strictly to the left of the straddling cut bond $B_i$, producing, up to the bond sign, two transpose-odd contractions $P_i Y_{x_i}$ and $Y_{x_i+1}$ at constant absolute gap weight $n_{\mathrm{b}}/r\le 4/b$ without Walsh expansion. (b)~Asymptotic copy budgets for predicting the time-even spin wave $Y_e$ with unlimited disjoint width-$w$ blocks ($C_\beta\log L\le w=o(L)$, $\beta>0$) below and above the direct real prediction radius $R=R_{\mathrm{dir}}$, with equality open.}
\label{fig:relay}
\end{figure*}
}{}

Three structural distinctions in Theorem~\ref{thm:relay} merit emphasis:
\begin{itemize}
\item \emph{Records vs.\ shots:} Above $R_{\mathrm{dir}}$, $S_{\mathbb{R}}=O_\varepsilon(1)$ is a \emph{copy} bound achieved by jointly processing the simultaneous outcomes of disjoint real spectral measurements on one copy; adversarial additive errors on \emph{individual} product expectations are a different resource, because expanding $\cos(\sum_{j=1}^M x_j)$ into individual product means uses up to $2^{M-1}$ products. Conversely, below $R_{\mathrm{dir}}$, exact real records succeed asymptotically while both shots and per-product noise pay $\exp(\Theta(L^2/w))$.
\item \emph{Pure real-effect price:} Unlike Proposition~\ref{prop:band_poly} (where a fixed number of complex windows achieves polynomial copy cost in the band), Theorem~\ref{thm:relay} gives both instruments the same unlimited block count, preparation class, and accuracy; Eq.~\eqref{eq:T_sharp} prices purely the real-effect restriction.
\item \emph{Sub-logarithmic widths at $\beta>0$:} The lower bounds $\log S_{\mathbb{R}}, \log(1/\delta_*)=\Omega(L^2/(w+1))$ in the proof below require no lower bound on $w$ and thus persist for every fixed $0<\varepsilon<R_{\mathrm{dir}}$ down to bounded or sub-logarithmic widths $w < C_\beta\log L$ as well.
\end{itemize}

\subsection{Short proof of the upper bounds: the stopped bond vote}

We present the complete core argument of Theorem~\ref{thm:relay} (further transfer details are in Parts~R and~T of~\cite{SM}).

\emph{Direct regime ($\varepsilon>R_{\mathrm{dir}}$) and complex bound ($S_{\mathbb{C}}=O_\varepsilon(1)$).}---For $\varepsilon>R_{\mathrm{dir}}$, the static $\mathcal{D}$ problem~\eqref{eq:R_primal} supplies a bounded real trigonometric score $p(Z,U) = \sum_\ell c_\ell \RePart(e^{i Q_\ell})$ (with finitely many frequencies, $\sum_\ell |c_\ell| = O_\varepsilon(1)$) achieving worst-case error strictly below $\varepsilon$ (Part~R of~\cite{SM}). Each generator $Q_\ell$ is a real symmetric linear combination of local operators on $(Z,U)$; discarding the $O(1/w)$ fraction of local summands crossing a width-$w$ tiling produces disjoint commuting real interval generators $Q_{\ell,j}$. On one fresh copy, sample a frequency $\ell$ with probability proportional to $|c_\ell|$, measure each $Q_{\ell,j}$ spectrally on its interval to obtain real outcomes $x_j$, and output $\sgn(c_\ell)(\sum_r |c_r|)\cos(\sum_j x_j)$ (or $\sin$). This bounded single-shot estimator uses only disjoint real POVMs and fills the remaining accuracy margin in $O_\varepsilon(1)$ independent copies by Hoeffding's inequality. With complex effects, the exact same spectral-sum procedure applies directly to every $(Z,U,V)$ frequency generator at any fixed $\varepsilon>0$ (no entangling measurement across intervals is needed; equivalently, one can run a forward complex estimator and its $K$-conjugate on separate copies), proving $S_{\mathbb{C}} = O_\varepsilon(1)$.

\emph{One gap at constant coefficient cost.}---To beat $R_{\mathrm{dir}}$ using real local effects at $\beta>0$, we must measure a finite $K$-even trigonometric score on $(Z,U,V)$ within a strict margin of $\varepsilon$. Use a random half-pair mask with strip length $h = \lfloor w/8 \rfloor$: tile the $O(L^2)$ aperture into pairs of adjacent $h$-site intervals, independently mark one half of each pair as a \emph{signal} half (probability $1/2$) and reserve the other half for \emph{votes}, and merge adjacent halves of the same type. Each signal cell and each internal reserved gap has length $h$ or $2h$. For a mask $r$, keep local summands of a fixed frequency generator $Q$ wholly inside retained signal halves and double them to form $Q_r$, with equilibrium variance $v = \lim\omega(Q^2)$. Because seam terms have vanishing fraction $O(1/h)$ and pair variance weights are $O(h/L)$ on the central scale and $O(h/L^2)$ on the exterior scale, the covariance of $(Q,Q_r,Q_s)$ for two independent masks converges in probability to that of $(G,G+G_1,G+G_2)$ with independent $N(0,v)$ variables, yielding the random-mask identity
\begin{equation}
N_\rho\bigl(e^{v/2}\mathbf{E}_r e^{i Q_r} - e^{i Q}\bigr) \longrightarrow 0
\tag{T2}\label{eq:T_mask}
\end{equation}
(and identically for $-Q$ and $\pm\overline{Q}$, since $\rho$ is real; Part~R of~\cite{SM}).

In each internal reserved gap, place $n_{\mathrm{b}} \asymp h$ disjoint, fixed-spaced Pauli bonds $B_i = \sgn(m_{YY}) Y_{x_i} Y_{x_i+1}$ in spatial order ($i=1,\dots,n_{\mathrm{b}}$). By Gibbs clustering~\cite{Mix} (Thm.~6.2 and Prop.~8.1), choosing a sufficiently large fixed spacing yields $b = |m_{YY}|/2 > 0$ such that the conditional reference expectation of each $B_i$ given all preceding bond outcomes in the gap is at least $b$. A majority vote over these bonds would have a Walsh expansion of absolute weight up to $2^{n_{\mathrm{b}}/2}$ per gap (exponential in $L^2$ across $L^2/w$ gaps). Instead, set $S_0 = 0$, $S_j = \sum_{i=1}^j B_i$, $r = \lfloor b n_{\mathrm{b}}/2\rfloor \ge 1$, and define the \emph{stopped bond vote}
\begin{equation}
P_i = \mathbf{1}\bigl\{\max_{0\le j<i} |S_j| < r\bigr\}, \qquad
\mathcal{V} = \frac{1}{r}\sum_{i=1}^{n_{\mathrm{b}}} P_i B_i.
\tag{T3}\label{eq:T_vote}
\end{equation}
Three elementary properties of $\mathcal{V}$ close the exponent gap:
\begin{enumerate}
\item \emph{Contraction:} On every joint eigenvector of the commuting bonds $(B_1,\dots,B_{n_{\mathrm{b}}})$, $r\mathcal{V}$ equals the walk $S_j$ stopped at its first hit of $\pm r$ or at step $n_{\mathrm{b}}$; thus $\|\mathcal{V}\| \le 1$ (allowing zero or fractional votes on the exceptional subspace).
\item \emph{Exponential accuracy:} For any $B_i\in\{\pm 1\}$ with conditional mean $\mu_i\ge b$, $\mathbf{E}[e^{-b B_i}\mid\mathcal{F}_{i-1}] = \cosh b - \mu_i\sinh b \le \cosh b - b\sinh b \le 1$, so $e^{-b S_j}$ is a nonnegative supermartingale starting at $1$. Optional stopping bounds the probability of hitting $-r$ before $+r$ by $e^{-br}$. If neither boundary is hit, then $S_{n_{\mathrm{b}}} < r \le b n_{\mathrm{b}}/2$, which has probability at most $e^{-b^2 n_{\mathrm{b}}/8}$ by conditional Hoeffding on the centered increments $B_i-\mu_i$. Hence
\begin{equation}
\Pr_\rho(\mathcal{V} \ne 1) \le e^{-br} + e^{-b^2 n_{\mathrm{b}}/8}.
\tag{T4}\label{eq:T_err}
\end{equation}
\item \emph{Straddling cut at constant coefficient cost:} In term $i$ of~\eqref{eq:T_vote}, cut the gap \emph{through bond $i$} (between $x_i$ and $x_i+1$)\ifrelayfig{~[Fig.~\ref{fig:relay}(a)]}{}. The entire projection $P_i$ lies strictly to the left of $x_i$, disjoint from $Y_{x_i}$ and $Y_{x_i+1}$, and is real symmetric as a joint spectral projection of commuting real symmetric prefix bonds; it is never expanded into bond monomials. Across the cut, the two factors are (up to $\sgn(m_{YY})$)
\begin{align*}
P_i Y_{x_i} \quad\text{(left)} \qquad\text{and}\qquad Y_{x_i+1} \quad\text{(right)},
\end{align*}
both of which are transpose-odd contractions. The sum of absolute coefficients across the entire gap is only $n_{\mathrm{b}}/r \le 4/b$ (for $b n_{\mathrm{b}}\ge 4$), independent of $h$ and $w$. Importantly, the stopping rule defines an operator; in a shot the index $i$ is sampled \emph{before} measurement, so there is no preliminary prefix measurement that could disturb later probes.
\end{enumerate}

\emph{Assembling intervals and counting copies.}---For one mask $r$, write the signal-cell product as $U = \bigotimes_{j=1}^M U_j$ ($U_j = e^{i Q_{r,j}}$, $M = O_\varepsilon(1 + L^2/w)$) and decompose $U_j^{[p]} = (U_j + (-1)^p U_j^{\mathsf{T}})/2$ for $p\in\{0,1\}$. In the even-parity expansion
\begin{align*}
\frac{U + U^{\mathsf{T}}}{2}
  = \sum_{p\in\{0,1\}^M,\;\sum p_j\text{ even}}
    \bigotimes_{j=1}^M U_j^{[p_j]},
\end{align*}
insert the stopped vote $\mathcal{V}_j$ in internal gap $j$ precisely when the cumulative parity bit $d_j = \sum_{i\le j} p_i \bmod 2$ equals $1$ (with $d_0=d_M=0$), calling the dressed sum $D$.

At the level of the \emph{mean operator}, condition on the joint spectral values of all votes $\{\mathcal{V}_j\}$. When every vote equals $\pm 1$, the multiplier on pattern $p$ is $\prod_{i=1}^M (\prod_{j=i}^{M-1} \mathcal{V}_j)^{p_i}$ (with empty product $1$ at $i=M$), which merely transposes some tensor factors of $(U+U^{\mathsf{T}})/2$ and therefore stays an average of tensor unitaries of norm at most $1$; multilinear interpolation extends $\|D\|\le 1$ to all intermediate spectral values in $[-1,1]$. On the all-$+1$ vote subspace, $D$ agrees identically with $(U+U^{\mathsf{T}})/2$, and both commute with that projection. By Eq.~\eqref{eq:T_err} and a union bound over the $M-1$ gaps,
\begin{align*}
N_\rho\bigl(D - (U+U^{\mathsf{T}})/2\bigr)
  \le 2\sqrt{C M e^{-c h}} \longrightarrow 0
\end{align*}
(and the same for adjoints) whenever $w \ge C_\beta\log L$ with sufficiently large $C_\beta$. Combining this with~\eqref{eq:T_mask} for $\pm Q$ and $\pm\overline{Q}$, and applying the bounded-score state-transfer bounds of Sec.~V \emph{before} expanding $D$ into individual measurement settings, guarantees that the thermal approximation error is never multiplied by the sampling budget. This already proves exact-record accuracy on $Y_e$.

At the level of a \emph{single setting}, expand each active $\mathcal{V}_j$ ($d_j=1$) into its $n_j$ cut terms via~\eqref{eq:T_vote}, and cut every inactive gap ($d_j=0$) without inserting any factor. On interval $j$, the total transpose parity is $d_{j-1} + p_j + d_j \equiv 0 \pmod 2$, the factors inside interval $j$ have disjoint supports, and the interval spans at most one signal cell plus parts of its two adjacent gaps, of total length at most $6h \le w$. Hence each interval carries a complex symmetric contraction $C_j = H_{j,0} + i H_{j,1}$, whose real and imaginary parts $H_{j,0}, H_{j,1}$ are real symmetric contractions measurable by the two-outcome real POVM $\{(I\pm H_{j,s})/2\}$. Expanding $\RePart(\bigotimes_{j=1}^M C_j)$ (or $\ImPart$) into products of $H_{j,s_j}$ uses at most $2^{M-1}$ quadrature patterns. Because even patterns $p$ biject with the $M-1$ gap bits $(d_1,\dots,d_{M-1})$, summing absolute weights over all frequencies, masks (convex weights), active bits, cut indices, and quadrature patterns gives
\begin{equation}
A_{\mathrm{prod}}
  \le C_\varepsilon \max_{\mathrm{masks}}\,
      2^{M-1}\prod_{j=1}^{M-1}\Bigl(1 + \frac{n_j}{r_j}\Bigr)
  \le \exp\Bigl(C'_\varepsilon\,\frac{L^2}{w}\Bigr),
\tag{T5}\label{eq:T_Aprod}
\end{equation}
since $n_j/r_j \le 4/b$ and $M = O_\varepsilon(1 + L^2/w)$. On each fresh copy, draw the frequency and mask with their absolute weights reweighted by the factor $2^{M-1}\prod_j(1+n_j/r_j)$, draw active bits $d_j$ independently with odds $n_j/r_j$, draw the cut index uniformly in each active gap, draw a quadrature pattern uniformly among the $2^{M-1}$ valid patterns, measure the disjoint two-outcome real POVMs on the resulting intervals, multiply the $\pm 1$ outcomes, and rescale by the signed normalization. Sampling the expanded terms in proportion to their absolute coefficients gives a shot bounded by $A_{\mathrm{prod}}$ with expectation equal to the dressed score mean; Hoeffding's inequality yields $S_{\mathbb{R}} = O_\varepsilon(A_{\mathrm{prod}}^2) = \exp(O_\varepsilon(L^2/w))$ copies, and adversarial additive error $\delta$ per product adds at most $A_{\mathrm{prod}}\delta$, proving both upper bounds in~\eqref{eq:T_sharp}.

\subsection{Necessity below \texorpdfstring{$R_{\mathrm{dir}}$}{R\_dir}: orbit repair and boundary deletion}

To prove the matching lower bounds for every fixed $0 < \varepsilon < R_{\mathrm{dir}}$ (Parts~R and~T of~\cite{SM}), note first that $R_{\mathrm{dir}}>0$ is witnessed immediately by the clipped two-patch contraction $h$ from Eq.~\eqref{eq:R_twopatch}: with the global spin flip $P = \bigotimes_j \sigma_j^x$, the spin-odd part $h_- = (h-PhP)/2$ produces normalized states $\sqrt{\rho}(I\pm a' h_-)\sqrt{\rho}$ with exact thermal mean energy (since $P$ fixes $\rho,H$ and flips $Y_e$) and entropy at most $\log(1+a')$, ruling out $S_{\mathbb{C}}=0$ as well.

Now fix any $0 < \varepsilon < R_{\mathrm{dir}}$ and pick a static pair $(h_1,h_2)$ in~\eqref{eq:R_primal} for $F_e$ and $\mathcal{D}=\sigma(Z,U)$ with half-gap strictly above $\varepsilon$, strict budget slack, and a positive floor. Work on the enlarged Gaussian space carrying all spatial increments realizing $(Z,U,V)$, and let $\mathcal{D}_*$ be generated by \emph{all} $K$-even linear increments there (including $Z$). Because $V$ is independent of $\mathcal{D}_*$, extending $(h_1,h_2)$ trivially along orthogonal coordinates yields $\mathbf{E}[h_i\mid\mathcal{D}_*] = \mathbf{E}[h_i\mid Z,U]$. Subdividing the support into $m_{\mathrm{mesh}}$ fine fixed macroscopic cells and letting $P_{m_{\mathrm{mesh}}}$ average over independent sign reversals of the $K$-odd fields in each cell, separated single-leg increments span densely after removing spatial diagonals of zero measure, proving strong $L^2$ convergence $\|P_{m_{\mathrm{mesh}}} h - \mathbf{E}[h\mid\mathcal{D}_*]\|_2 \to 0$ (Part~R of~\cite{SM}). Discretizing $(h_1,h_2)$ into symmetric product bins and performing orbit repair on the fine fixed mesh (setting $h_i' = h_i m_*/m_i + d$ with $m_* = \min(m_1,m_2)$ for entropy, or midpoint repair on good orbits for the band/intersection) equalizes the independent-reflection orbit averages \emph{identically} while preserving strict budget slack and half-gap above $\varepsilon$.

Shrink each active cell slightly to a core separated from neighboring odd-capable cores by empty corridors of macroscopic length $D \ge c_\varepsilon L^2$ (keeping all central $Z$-tests in one real core). On each core, take a finite sequential POVM of smooth Lipschitz bin square roots and average each effect family with its \emph{whole-core transpose} at the reflected label, yielding a POVM $\{E_i(y)\}$ obeying $E_i(y)^{\mathsf{T}} = E_i(ry)$ identically. Forming $A_i = \sum_y h_i'(y) E_y$ produces bounded positive local relative matrices whose independent-transpose average of $A_1 - A_2$ vanishes \emph{identically as a matrix}, with a finite tensor expansion of definite core transpose parities whose sum of products of norms is bounded independently of $L$.

Every summand $h$ in $A_1 - A_2$ therefore contains at least one odd core. Summands of odd total parity vanish identically against every real product after Gibbs sandwiching. Every summand $h$ of even total parity has at least two odd cores (both exterior, since the central core is real), leaving an empty corridor of length $D \ge c_\varepsilon L^2$ after its first odd core and before the next, with odd transpose parity on both sides and the identity throughout the corridor.

\begin{lemma}[Termwise boundary-deletion bound]
\label{lem:deletion}
Let $h$ be a bounded operator of even total transpose parity splitting across an empty identity corridor of length $D$ into two odd-parity sides, and let $O$ be any tensor product of real symmetric contractions on disjoint intervals of length at most $w$ (for an arbitrary partition). Then, for constants $C_1, c_1 > 0$ depending only on $\beta, J, \Delta$,
\begin{equation}
\bigl|\Tr\bigl[\sqrt{\rho}\,h\sqrt{\rho}\,O\bigr]\bigr|
  \le C_1 \|h\|\,\exp\!\biggl(-\frac{c_1 D}{w+1}\biggr).
\tag{T6}\label{eq:T_del}
\end{equation}
If $O \ge 0$ is a product of positive real effects, the right-hand side acquires the additional factor $\omega(O)$.
\end{lemma}

\begin{proof}[Proof sketch]
Inside the corridor, pick $n_c \asymp D/(w+8r_0)$ partition boundaries separated by at least $8r_0$ bonds (with a large fixed $r_0$; pad uncovered sites by identities). For $S\subset [n_c]$, let $H_S$ delete the crossing bonds at $S$, $\rho_S = e^{-\beta H_S}/\Tr e^{-\beta H}$, and $W_S = \rho^{-1/2}\sqrt{\rho_S} = e^{\beta H/2} e^{-\beta H_S/2}$. Whenever $S\ne\emptyset$, $\sqrt{\rho_S} h \sqrt{\rho_S}$ splits across a deleted partition boundary into two disjoint odd-parity sides, so $\Tr(\sqrt{\rho_S} h \sqrt{\rho_S} O) = 0$. Hence $\Tr(\sqrt{\rho} h \sqrt{\rho} O) = \Tr(\sqrt{\rho} T_{n_c}\sqrt{\rho} O)$ with
\begin{align*}
T_{n_c} = \sum_{S\subset [n_c]} (-p)^{|S|} W_S h W_S^*, \qquad 0 < p < 1.
\end{align*}
Ordering deletions left to right, decompose each conjugation map $X \mapsto W_j(A) X W_j(A)^*$ into its radius-$r_0$ restricted map (which is independent of previous deletions $A$ and satisfies $m_0 I \le W_j^{(r_0)}(W_j^{(r_0)})^* \le M_0 I$) plus telescoping differences at radii $l > r_0$, each of operator-to-operator norm at most $C e^{-kl}$ by complex-time locality~\cite{Local} (Thm.~2.3, uniform under bond deletion). Fix $p \le 1/(2M_0)$ and $q = 1 - p m_0 < 1$. In the expansion of $T_{n_c}$, fixing the subset $B$ of difference terms and their radii $l_j > r_0$ excludes at most $\sum_{j\in B} C_2(1 + l_j/r_0)$ centers whose $r_0$-collars overlap enlarged supports (plus at most two near corridor ends). Every remaining center lies inside the identity corridor disjoint from $h$ and all active supports, so summing its deletion bit yields a factor $I - p W_j^{(r_0)}(W_j^{(r_0)})^*$ of norm at most $q$. Summing excluded bits crudely by $1+pM_0$ gives, with $A_0 = (1+pM_0)/q$,
\begin{align*}
\|T_{n_c}\| \le C' \|h\|\, q^{n_c}\biggl(1 + \sum_{l>r_0} p C e^{-kl} A_0^{C_2(1+l/r_0)}\biggr)^{n_c}.
\end{align*}
Choosing $r_0$ large enough makes $q$ times the bracket strictly less than $1$, proving $\|T_{n_c}\| \le C_1 \|h\| e^{-c_1 D/(w+1)}$ and hence both claims (since $|\Tr(T_{n_c}\sqrt{\rho} O\sqrt{\rho})| \le \|T_{n_c}\|\,\omega(O)$ for $O\ge 0$).
\end{proof}

Crucially, Lemma~\ref{lem:deletion} applies termwise to $A_1 - A_2$ with no upper restriction on $w$ relative to $\log L$. Write $\widetilde{\Gamma}_i = \sqrt{\rho} A_i \sqrt{\rho}$ (with traces $z_i = \Tr\widetilde{\Gamma}_i$ arbitrarily close to one after refinement), set $z = (z_1+z_2)/2$, and form the common spin-flip symmetrized normalization
\begin{align*}
X_1 = \frac{\widetilde{\Gamma}_1 + P\widetilde{\Gamma}_2 P}{2z}, \qquad
X_2 = P X_1 P.
\end{align*}
Because $X_1 = \frac{z_1}{2z}(\widetilde{\Gamma}_1/z_1) + \frac{z_2}{2z} P(\widetilde{\Gamma}_2/z_2)P$ is a convex mixture of normalized outputs and their spin flips, $X_1$ and $X_2$ preserve all band and entropy slack without needing separate normalizations; their difference $X_1 - X_2$ is the spin-odd part of $(\widetilde{\Gamma}_1-\widetilde{\Gamma}_2)/z$, so the $C e^{-c L^2/(w+1)}$ bound survives; their $Y_e$ half-gap equals $\Tr[(\widetilde{\Gamma}_1-\widetilde{\Gamma}_2)Y_e]/(2z) > \varepsilon$; and since $PHP=H$, they share the exact same mean energy! Their common energy excess $e = \Tr(X_1 H_c)$ (where $H_c = H - \omega(H)$) is bounded independently of the box length $n_{\mathrm{box}}$ at fixed $L$ by clustering. Because $\omega|H_c| \ge c_0\sqrt{n_{\mathrm{box}}}$ (proved by isolating local bond regions, bounding $\omega H_c^2 \gtrsim n_{\mathrm{box}}$ and $\omega H_c^4 = O(n_{\mathrm{box}}^2)$, and interpolating; Part~R of~\cite{SM}), setting $T = \sgn(H_c) - \omega\sgn(H_c)$ and adding the identical traceless correction
\begin{align*}
\Gamma_i = X_i - \frac{e}{\omega|H_c|}\sqrt{\rho}\,T\sqrt{\rho} \qquad (i=1,2)
\end{align*}
enforces $\Tr\Gamma_i H = \omega(H)$ identically, has vanishing relative norm as $n_{\mathrm{box}}\to\infty$ (preserving positivity, band, and entropy via slack and operator monotonicity of $\log$), and leaves $\Gamma_1 - \Gamma_2 = X_1 - X_2$ unchanged.

Finally, on every unit real product $O$, $|\Tr[(\Gamma_1-\Gamma_2)O]| \le C e^{-c L^2/(w+1)}$, so the shared midpoint defeats any per-product adversarial tolerance $\delta \ge C e^{-c L^2/(w+1)}$. For any disjoint real product POVM $\{O_\omega\}$, summing the positive-effect version of Lemma~\ref{lem:deletion} bounds the one-copy total variation distance by $\frac{1}{2}\sum_\omega C e^{-c L^2/(w+1)}\omega(O_\omega) = \frac{C}{2} e^{-c L^2/(w+1)}$ uniformly over partitions. Telescoping conditional transcript laws over $S$ copies with arbitrary classical feedback bounds the $S$-copy total variation by $\frac{CS}{2} e^{-c L^2/(w+1)}$; distinguishing $\Gamma_1$ and $\Gamma_2$ at tolerance $\varepsilon$ with success $2/3$ requires total variation at least $1/3$, completing the proof of Eq.~\eqref{eq:T_sharp}.

\section{Microscopic foundations, fixed-order constructions, and companion systems}

We summarize the microscopic strong approximations, state-transfer inequalities, fixed-order lifting constructions, and companion regimes that anchor Secs.~I--IV (detailed in Secs.~1--10 of~\cite{SM}).

\subsection{Microscopic strong approximations and state transfer}

Write $N_\rho(A)^2 = \Tr\rho A^\dagger A$, and let $\simeq$ denote vanishing error in $N_\rho$ under the ordered limits (volume first, then $L\to\infty$ at fixed local approximants and spatial cutoff $M$, then refining approximants and removing $M$).

\emph{XXZ spin input~\cite{Spin}.}---On the invariant spatial covariance space with inner product $(A,B) = \sum_x \omega(A^\dagger B_x)_c$, the spin-$n/2$ auxiliary transfer matrices yield pullbacks $M_I$ whose normalized auxiliary traces of $i M_I^\dagger \partial_u M_I|_{u=0}$ have bulk means $\mu_n$ obeying $n\mu_n \to 4\chi > 0$; centering and dividing by $\mu_n$ for large $n$ defines $q_n$, with $B = \lim_n (q_n, |\mathsf{V}| q_n) \in (0,\infty)$ (strict positivity follows at $\beta=0$ from the overlap $J^3\Delta/16$ with spin times energy current, and at $\beta>0$ from the homogeneous positive-field ladder taking $n\to\infty$ before zero field~\cite{Spin}). Writing $\mathcal{Y}$ for the initial spin-even field in the spatial norm, the microscopic input from~\cite{Spin} (Supplemental Material, Secs.~D1, D4--D10.1) is
\begin{equation}
\begin{aligned}
&\sum_i g(i/L)(\alpha_{L\tau}z_i - z_i) \\
&\quad \simeq \sqrt{\chi}\iint g'(y)\,Z(dy)\,
  \mathcal{Y}\bigl(du;\,b((u-y)/\tau)\bigr), \\
&Y_L \simeq L^{-1/2}\sum_{|i|\le ML} z_i f(i/L+X_L), \\
&X_L = L^{-1}\sum_{|j|>2ML} [b_{\mathrm{app}}(j/(L^2\tau))]_j.
\end{aligned}
\tag{M1}\label{eq:M_spin_input}
\end{equation}
The first line denotes simple off-diagonal rectangle products on scale $L$ with the shrinking coincidence strip removed; the second uses a single self-adjoint exterior sum $X_L$ built from local Hermitian spin-even approximants to $b$, omitting supports meeting the exclusion region. (Reference~\cite{Spin}, Eq.~(25), separately shows that the same crossing kernel exhausts the integrated longitudinal spin-current variance rate in equilibrium.)

\emph{State transfer and Gaussian limits.}---In the operator band $\Gamma-\rho = \sqrt{\rho} H_{\mathrm{rel}}\sqrt{\rho}$ with $\|H_{\mathrm{rel}}\|\le a$, splitting any Hermitian residual $R = Y_L - P$ into positive and negative parts gives $|\Tr(\Gamma-\rho)R| \le a\omega|R| \le a N_\rho(R)$. Under $D(\Gamma\|\rho)\le C$, binary data processing~\cite{DP} bounds the trial probability of any reference event of probability at most $r$ by $b_C(r) = \min\{1,(C+\log 2)/\log(1/r)\}$, so a bounded Hermitian error $D$ satisfies $|\Tr\Gamma D| \le \eta + \|D\| b_C(\min(1, N_\rho(D)^2/\eta^2))$ for every $\eta>0$. Unbounded Hermitian observables $A$ are clipped at level $M$, with tail $\mathbf{E}_\Gamma |A|\mathbf{1}_{|A|>M} \le (C + \log\omega e^{t|A|\mathbf{1}_{|A|>M}})/t$ whenever all fixed linear exponential moments are bounded in $\rho$.

Noncommuting bounded functions are compared by the Lipschitz Hilbert--Schmidt inequality: for Lipschitz $h$ and Hermitian $A,B$, spectral expansion gives $\|h(A)\sqrt{\rho} - \sqrt{\rho} h(B)\|_{\mathrm{HS}} \le \Lip(h)\|A\sqrt{\rho} - \sqrt{\rho} B\|_{\mathrm{HS}}$, hence
\begin{equation}
\begin{aligned}
N_\rho\bigl(h(A)-h(B)\bigr) &\le \Lip(h)\Bigl[N_\rho(A-B) \\
&\quad + 2\|[B,\sqrt{\rho}]\|_{\mathrm{HS}}\Bigr].
\end{aligned}
\tag{M2}\label{eq:M_lip}
\end{equation}
Placing the operator with vanishing half-density commutator on the right transfers clips and shift coefficients: $\|[Y_\pm,\sqrt{\rho}]\|_{\mathrm{HS}}\to 0$ by stationarity and continuity, and scaled invariant even fields have vanishing commutator after local refinement. For XXZ Gibbs states, exponential clustering~\cite{Mix} implies that two intervals separated by $r$ satisfy $(1-C_0 e^{-cr})\rho_A\otimes\rho_B \le \rho_{AB} \le (1+C_0 e^{-cr})\rho_A\otimes\rho_B$. Revealing diagonal spins left to right gives a summable exponential convolution bound on martingale differences of $Z_L(f)$, so conditional Hoeffding and stationarity supply uniform sub-Gaussian tails for $Y_\pm$; summable ordered cumulants give joint convergence of normalized local sums to independent Gaussian coordinates. Finite continuous partitions of unity measured by square-root instruments transfer band and entropy constraints to limiting classical laws by data processing~\cite{DP}, while $i \mapsto \sqrt{\rho} E_i \sqrt{\rho}/\omega(E_i)$ lifts bounded classical cylinder reweightings to quantum trials.

\subsection{Fixed-order lifting and the trace tail transition}

\emph{Single-shell repair and exact-window lifting.}---On the Gaussian reference $P$, replacing $\psi$ by a finite-coordinate compact continuous $\psi_*$ with $\|\psi_*\| \le 1$ and $\delta^2 = \mathbf{E}\|\psi-\psi_*\|^2$ shifts entropy-class means by at most $e_C(\delta) = \inf_{t>0}[C+\log(1+(e^{2t^2}-1)\delta^2/4)]/t$ (and $a\delta$ in the band). In the band, $L^1(P)$ duality gives Eq.~\eqref{eq:band}; under entropy, tilting by $\exp[Z(t\psi-l)]$ with $l(g)=u+Vg$ attains Eq.~\eqref{eq:entropy}. To match all fixed moments beyond degree two statically, take two laws on $\mathbb{R}^n$ agreeing through degree two with signed moment differences $d_\alpha$ and first differing degree $l\ge 3$. With a smooth nonnegative bump $w$ on the annulus $1<|y|<2$ and positive-definite Gram matrix $M = \int w p p^{\mathsf{T}}\,dy$ for $p(y)=(y^\alpha)_{|\alpha|\le k}$, set
\begin{equation}
\begin{aligned}
\zeta_R &= w\,p^{\mathsf{T}} M^{-1} b(R), \\
b_\alpha(R) &= \begin{cases}
0, & |\alpha|<l, \\
-R^{l-|\alpha|} d_\alpha, & l\le |\alpha|\le k.
\end{cases}
\end{aligned}
\tag{M3}\label{eq:M_shell}
\end{equation}
Adding the positive and negative parts of $R^{-n-l}\zeta_R(x/R)\,dx$ to the two laws and normalizing by $1+R^{-l}\int(\zeta_R)_+$ cancels every moment difference through degree $k$ at entropy surcharge $O_k(R^{2-l})$ and linear-growth signal shift $O_k(R^{1-l})$, both vanishing as $R\to\infty$; iterating across disjoint outer annuli matches all raw moments simultaneously (Sec.~2 of~\cite{SM}).

To lift fixed-$k$ matched static laws to exact finite-volume $k$-window equality, place $m\ge k$ active cells per coarse group separated by gaps of width $2w_L$ (so every sliding window meets at most one active cell), quantize each cell's randomized rank into $K$ equiprobable bins with effects $E_{ib}$, and repair finite-$m$ histogram moment discrepancies via a compact-bump Gram inverse. Conditional on the histogram counts $N_{gb}$, the probability of $r$ specified cell labels with multiplicities $r_{gb}$ is the degree-$\le r$ falling-factorial polynomial
\begin{equation}
\prod_g \frac{\prod_b (N_{gb})_{r_{gb}}}{(m)_{\sum_b r_{gb}}}, \qquad
(n)_r = n(n-1)\cdots(n-r+1),
\tag{M4}\label{eq:M_falling}
\end{equation}
so matching histogram moments through degree $k$ enforces exact operator equality on every union of at most $k$ sliding windows at $\beta=0$ (with remote dimers fixing $\Tr\Gamma H = \omega(H)$ at $\beta=0$; Secs.~4--5 of~\cite{SM}). For fixed $k$ at $\beta>0$, opening cell-end bonds to $\rho_0 = \bigotimes_i \rho_i \otimes \rho_{\mathrm{rest}}$, localizing $V = \rho_0^{-1/2}\rho^{1/2}$ within distance $d$ of the cuts via complex-time tails~\cite{Local,Mix,Spin} to $V_d$, and replacing each cell block $P_{ib}=\sqrt{\rho_i}E_{ib}\sqrt{\rho_i}$ by the two-edge repair (with end strips $B_i$ of width $2d$ and remaining interior $I_i$)
\begin{equation}
P'_{ib} = P_{ib} - \rho_{I_i}^0 \otimes \Tr_{I_i}(P_{ib} - \rho_i/K)
\tag{M5}\label{eq:M_gibbs}
\end{equation}
equalizes every two-edge marginal before conjugating by $V_d^\dagger(\cdot)V_d$, preserving exact $k$-window equality at fixed $m$ (Sec.~4 of~\cite{SM}); for growing $k$ and exact $\beta>0$ mean energy, the random-segment channel~\eqref{eq:W_segments} supersedes fixed-$m$ restoration.

\emph{Tail transition at $\beta=0$.}---Under the trace convex budget~\eqref{eq:intermediate}, Fenchel duality gives for $k\ge 1$ (Sec.~7 of~\cite{SM})
\begin{equation}
\begin{aligned}
\mathcal{R}_k &= \tfrac{1}{2}\inf_{P\in\mathcal{P}_k}\bigl[U(F-P)+U(-F+P)\bigr], \\
U(A) &= \inf_{\lambda>0,\,c_0\in\mathbb{R}}\bigl\{c_0+\lambda D_0
  +\lambda\mathbf{E}\Phi_p^*\bigl((A-c_0)/\lambda\bigr)\bigr\}.
\end{aligned}
\tag{M6}\label{eq:M_dual}
\end{equation}
Thresholding a sub-Gaussian reference variable at likelihood $e^{r^2/4}$ yields selected tail $T(r) = O(\exp[-c'r/\log^p(e+r)])$ and $m$th-moment growth $O(m\log^p(e+m))$. On the upper side $p\le 1$, truncating $f$ to spatial frequencies $|\xi|\le K$ and tracking the half-difference $D(t)$ of $\sqrt{\chi}\,Z(f_K(\cdot+t\sigma_X G))$ via Bang's disjoint-strip derivative traversal~\cite{Bang} gives
\begin{equation}
\begin{aligned}
&\sum_{n=m+1}^k \bigl[e A_1 n\log^p(e+n)\bigr]^{-1} > 1 \\
&\implies \mathcal{R}_k \le M_0 e^{-m}
  + \sqrt{\chi}\|f-f_K\|_2\int T(r)\,dr,
\end{aligned}
\tag{M7}\label{eq:M_bang}
\end{equation}
driving $\mathcal{R}_k\to 0$ as $k\to\infty$ because the series diverges for $p\le 1$. On the lower side $p>1$, pick $1<q<p$ and convolve centered uniform variables of half-widths $c'/[j\log^q(e+j)]$ to obtain a smooth compact frequency bump whose shifted inverse transform $g$ has every moment zero and $q$-subexponential decay dominating $\Phi_p$'s cost factor; pairing $h_\pm = 1 - \epsilon + \frac{\epsilon}{m\gamma_1(G)}(|g(G)|\pm\sgn(U)g(G))$ with a spin coordinate $U$ along $\int f(\cdot+\sigma_X x)g(x)\,dx\ne 0$ leaves a strict positive floor across all fixed orders.

\subsection{Calibrated Bose gas, ballistic spin clock, and hard rods}

\emph{Calibrated repulsive Bose gas.}---For $H_N = -\sum\partial_i^2 + 2c\sum_{i<j}\delta(x_i-x_j)$, let $K(k)=2c/(c^2+k^2)$, $l=\log(1+z\exp[-\beta k^2 + K*l/(2\pi)])$, $\theta=1-e^{-l}$, $D=(1-K*(\theta\,\cdot)/(2\pi))^{-1}$, $A=D1$, $r=\theta A/(2\pi)$, $F_0=r(1-\theta)$, $v=D(2k)/A$, $U(p,k)=(DK)(p,k)/A(k)$, $d\chi_g=F_0 A^2\,dk$, and $\gamma(k)=\int F_0(p)U(p,k)^2|v(p)-v(k)|\,dp$. The microscopic input~\cite{Gas} gives the bare density amplitude for disjoint soft moves $d_\alpha$ and one hard move $m-\sum d_\alpha$ as the reordering sign times
\begin{align*}
&\frac{A(k)}{\sqrt{L}}
  \exp\!\biggl[-\frac{b_0}{24}\int F_0(p)U(p,k)^2\,dp\biggr] \\
&\qquad \times \prod_\alpha\frac{q U(p_\alpha,k)}{2\pi d_\alpha}\bigl(1+o(1)\bigr),
\end{align*}
exhausting $\chi_g$, together with empirical velocity control $\sup_K|v_L-v|=O_K(L^{-1/2})$ in thermal rms and a positive path-renewal representation supplying uniform exponential moments of the bare wave at fixed $b_0$. The initial record comprises nonzero integer harmonics of $L^{-1/2}$-scaled rapidity-marked densities and offset density waves $q_j=2\pi(m+j)/L$ filtered by $H_n(\Delta Q_g/q_j)$~\cite{Gas} to reproduce the deterministic midpoint phase up to $O_K(s^2/b_0)$ (Sec.~8 of~\cite{SM}). On the offset circle $x\in[0,1]$, defining
\begin{align*}
\Theta_\lambda(k,x) &= \sqrt{b_0}\sum_{d\ne 0}\int
  \frac{U(p,k)}{2\pi d} \\
&\quad \times e^{2\pi i d[(v(p)-v(k))\lambda-x]} G_d(dp), \\
W &= (\Theta_{s/b_0}-\Theta_0)/i,
\end{align*}
reduces the calibrated target at aspect $b_0$ to Eq.~\eqref{eq:target} with $\psi_{b_0}=(\cos W,\sin W)$ on $d\mu = d\chi_g\,dx/\chi_g$. As $b_0\to\infty$, the variance of $W(k,x)$ tends to $s\gamma(k)$ while distinct-offset covariances vanish, so the soft Hermite residual $r_j = \psi_{b_0}-\Pi_{<j}\psi_{b_0}$ satisfies $\langle r_j(G),r_j(G')\rangle \to K_j(\lambda) = \int d\mu\,e^{-s\gamma}\sum_{n\ge j}(\lambda s\gamma)^n/n!$ for a $\lambda$-correlated soft copy $G'$. This collapses the entropy problem at $j=2$ to $\sqrt{2C}\,d_{\min(j,2)}$ and, via Wick $L^4$--$L^1$ interpolation against $S=\sgn Z(r_j)$, proves sharpness of $a\sqrt{2/\pi}\,d_j$ in Eq.~\eqref{eq:gas}; translating by $\pi/q$ realizes the witness reflection across total-momentum sectors while preserving every sector density matrix.

\emph{Ballistic spin clock.}---On the easy-axis XXZ chain at $\beta=0$ and the shorter ballistic clock $t=L\tau$, $Z_L(f)$ equals its initial value up to $o(1)$ by~\eqref{eq:M_spin_input}, requiring one window below the static half-gap. The leading \emph{change} $A_L = \sum_i g(i/L)(\alpha_{L\tau}z_i - z_i)$ converges in $N_\rho$ to the bilinear form $A$ in the first line of~\eqref{eq:M_spin_input} with kernel $K_g(y,u)=g'(y)b((u-y)/\tau)$: two windows suffice at every positive tolerance, whereas the exact one-window band radius is
\begin{equation}
a\,\mathbf{E}|A| = a\sqrt{2\chi/\pi}\,\mathbf{E}\sqrt{\sum_i s_i^2 G_i^2},
\tag{M8}\label{eq:M_short_spin}
\end{equation}
where $s_i$ are the singular values of $K_g$ and $G_i$ are independent standard normals (Sec.~9 of~\cite{SM}). By contrast, a single spin preparation $\Gamma\propto\exp Z_L(h_0)$ leaves the exterior thermal, producing the heat response $\chi\langle h_0, e^{(B/2)\tau\partial^2}f\rangle + o(1)$ at $L^2\tau$ and zero leading bilinear change at $L\tau$, where one initial mean field suffices~\cite{Spin}.

\emph{Moving hard-rod pulse.}---For classical equal-mass hard rods of length $a$ exchanging speeds $v>0$ and $0$ in a hard-core Gibbs reference of activity $e^{a\Lambda(x/L)}[\lambda\delta_v(dw)+b(x/L)\delta_0(dw)]dx$ ($\Lambda=\lambda+b$, $\lambda>0$, smooth nonzero compact $b\ge 0$ strictly right of zero; likelihood-band half-width $\alpha$), at $t=L^2\tau$ with $D=(1+a\lambda)vt$, $s=a\sqrt{\lambda v\tau}$, and $F(x)=\Lambda(x)/(1+a\Lambda(x))$, the incoming bath count $G_L$ translates the \emph{ordinary} macroscopic density in the moving frame (Sec.~10 of~\cite{SM}; cf.~\cite{FO}):
\begin{equation}
\begin{aligned}
G_L &= \frac{(1+a\lambda)\bigl(N[-D,0)-\lambda vt\bigr)}{L\sqrt{\lambda v\tau}}, \\
\mathcal{F}(g) &= \int f(u)\,F(u+sg)\,du, \\
\frac{1}{L}\sum_i f\bigl((x_i(t)&+a\lambda vt)/L\bigr)
  = \mathcal{F}(G_L) + o_{L^2}(1).
\end{aligned}
\tag{M9}\label{eq:M_rods}
\end{equation}
Given all joint marked configurations on $k$ sliding physical windows of length at most $w_L$, the band radius is $\alpha\inf_{\deg P\le k}\mathbf{E}|\mathcal{F}(G)-P(G)|$, and under the convex tail budget~\eqref{eq:intermediate} the radius satisfies~\eqref{eq:M_dual} with target $\mathcal{F}(G)$ and exhibits the exact same sharp transition at $p=1$ (without imposing fixed mean energy on unbounded-likelihood rod selections). Thus the $p=1$ barrier stems purely from resolving a randomly shifted macroscopic profile, independent of quantum noncommutativity or the white-noise carrier $Z$.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25892761/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25892761}{source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\appendix*
\section{Spin-wave resolution and strict witnesses}

Here we derive the Fourier--Hermite resolution bounds for Eq.~\eqref{eq:band}, the explicit strict witnesses underlying Fig.~\ref{fig:windows}(b), and the monochromatic high-frequency threshold $k\sim\Omega^2/2$ (detailed in Sec.~6 of~\cite{SM}).

\emph{Two-sided Hermite bracket.}---Using the unitary spatial Fourier transform, define $d\nu(\xi)=\chi|\widehat{f}(\xi)|^2 d\xi$ and $y=\sigma_X^2\xi^2$, and set $d_k^{\mathrm{spin}}=\mathcal{R}_k/a$ in~\eqref{eq:band}. For $v>1/2$ and orthonormal oscillator functions $\varphi_k(x)=H_k(x)e^{-x^2/2}/\sqrt{2^k k!\sqrt{\pi}}$,
\begin{align*}
d_k^{\mathrm{spin}} &\ge
  \frac{\sqrt{2/\pi}}{\sqrt{2}\,\pi^{1/4}\|\varphi_k\|_\infty}
  \biggl(\int e^{-y/2}\frac{(y/2)^k}{k!}\,d\nu\biggr)^{1/2}, \\
d_k^{\mathrm{spin}} &\le
  \sqrt{\frac{2}{\pi}}\frac{\sqrt{v}}{(2v-1)^{1/4}}
  \biggl(\int Q_k(vy)\,d\nu\biggr)^{1/2}.
\end{align*}
For the upper bound, expand $e^{i\xi\sigma_X G}$ in orthonormal Hermites of the auxiliary Gaussian $\gamma_v \sim N(0,v)$, whose coefficients are $e^{-vy/2}(i\xi\sigma_X\sqrt{v})^j/\sqrt{j!}$, and keep $j<k$ (one leg is spin). Conditional on $G$, the absolute Gaussian error is $\sqrt{2/\pi}$ times its rms; changing density back to $\gamma_1$ by Cauchy--Schwarz multiplies by $(\int \gamma_1^2/\gamma_v)^{1/2}=\sqrt{v}/(2v-1)^{1/4}$, and Parseval yields the bound. For the lower bound, test~\eqref{eq:band} against $\sgn(Z(g))\varphi_k(G)/\|\varphi_k\|_\infty$ ($\|g\|_2=1$). Spin-free moments vanish, and $\gamma_1\varphi_k$ annihilates powers below $k$. Integrating by parts in $e^{-x^2}$ evaluates its Fourier transform at $\xi\sigma_X$ as $(i\xi\sigma_X)^k e^{-y/4}/(\sqrt{2}\,\pi^{1/4}\sqrt{2^k k!})$, and optimizing the real unit vector $g$ by Parseval gives the lower bound; oscillator energy bounds $\|\varphi_k\|_\infty \le \sqrt{2}(2k+1)^{1/4}$. Hence $d_k^{\mathrm{spin}}>0$ for every nonzero $f$ and $\sigma_X>0$, while $v=1$ shows $d_k^{\mathrm{spin}}\to 0$. For band-limited tests of finite essential outer frequency $K>0$ ($\Omega=K\sigma_X$), setting $v=(1+1/k)/2$ and applying Stirling gives $\log d_k^{\mathrm{spin}} = -\frac{k}{2}\log(2k/(e\Omega^2)) + o(k)$, so the required order at $l=\log(a/\varepsilon)\to\infty$ is asymptotic to $2l/W(4l/(e\Omega^2))$ ($We^W$ being the argument).

\emph{Strict numerical witnesses on the fixed-order apparatus.}---Fix a real smooth compact envelope $l_0\ne 0$ and normalize $f_R(x)=c_R R^{-1/2}l_0(x/R)\cos(\xi x)$ as in~\eqref{eq:reading}. Let $S_{\mathrm{cov}}$ be the $2\times 2$ covariance of the initial spin integrals weighted by $c_R R^{-1/2}l_0(x/R)\cos(\xi x)$ and $-c_R R^{-1/2}l_0(x/R)\sin(\xi x)$, and whiten them to independent standard normals $(U_0,V_0)$. With $\Omega=\xi\sigma_X$, the reference rms distance from $F$ to $F_\Omega = U_0\cos(\Omega G)+V_0\sin(\Omega G)$ is bounded by
\begin{align*}
\delta_R = \sqrt{\chi}\,|c_R|\sigma_X \|l_0'\|_2 / R
  + \|S_{\mathrm{cov}}^{1/2}-I\|_{\mathrm{Frob}},
\end{align*}
which vanishes as $R\to\infty$ because the Fourier component of $l_0^2$ at $2\xi R$ tends to zero. Set $\Omega=1$ and fix $R$ once so that $\delta_R < 0.005$.

For the band $a=0.8$ ($0.2\rho\le\Gamma\le 1.8\rho$), the chord bound on $x\log x$ gives $D(\Gamma\|\rho) \le (1.8\log 1.8 + 0.2\log 0.2)/2 < 0.369 < 1/2$, so the entire band lies strictly inside the entropy budget. At $k=4$, taking $v=5/8$ in the upper Hermite bound and using $Q_4(v)\le v^4/24$ gives
\begin{align*}
\mathcal{R}_4 \le 0.8\biggl[
  \sqrt{\frac{2}{\pi}}\frac{\sqrt{v}}{(2v-1)^{1/4}}
  \frac{v^2}{\sqrt{24}} + 0.005\biggr] < 0.062.
\end{align*}
At $k=3$, put $b_* = \sqrt{2\log 2}$ and consider the bounded contrast $H_3 = \sgn(V_0)\sgn(G)\sgn(b_*-|G|)$. Oddness in both $V_0$ and $G$ kills every cubic or lower monomial in $(U_0,V_0,G)$ except $V_0 G$ and $U_0 V_0 G$. The term $U_0 V_0 G$ vanishes by independence of $U_0$, and $V_0 G$ vanishes because $\mathbf{E}[|G|\sgn(b_*-|G|)] = \sqrt{2/\pi}(1-2e^{-b_*^2/2}) = 0$. Pairing $H_3$ with $F_1$ yields $(2/\pi)\bigl[2\int_0^{b_*}-\int_0^\infty\bigr]\sin x\,e^{-x^2/2}\,dx$. Since $\sin x \ge x - x^3/6$ on $[0,b_*]$, the first integral is at least $1/2-(1-\log 2)/6$; integrating the alternating power series of $\sin x$ term by term bounds the second integral above by $1-1/3+1/15-1/105+1/945 < 0.725$. Subtracting the finite-envelope error $\delta_R < 0.005$ proves
\begin{align*}
\mathcal{R}_3 \ge 0.8\biggl[
  \frac{2}{\pi}\biggl(1 - \frac{1-\log 2}{3} - 0.725\biggr)
  - 0.005\biggr] > 0.083.
\end{align*}

For the entropy constraint $D(\Gamma\|\rho)\le 1/2$ without a likelihood band, keep $G$ thermal and shift the conditional means of $(U_0,V_0)$ by
\begin{align*}
\pm \frac{0.96}{\sqrt{1-2/e}}\bigl(\cos G - e^{-1/2},\;
  \sin G - e^{-1/2}G\bigr),
\end{align*}
which is proportional to the $L^2$ regression residual of $(\cos G,\sin G)$ on $\{1,G\}$ by Gaussian integration by parts. The two laws match all moments through degree two, cost $0.96^2/2 = 0.4608$~nat in relative entropy, and produce half-gap $0.96\sqrt{1-2/e} > 0.493$ on $F_1$. Passing to the true finite train loses at most $0.96\delta_R$ by Cauchy--Schwarz. Reserving less than $0.01$~nat and $0.01$ half-gap loss for the single-shell repair~\eqref{eq:M_shell} at arbitrary fixed $k$ (or its all-order iteration) and another $0.01$ half-gap loss for finite-volume exact-window lifting yields
\begin{align*}
0.96\sqrt{1-2/e} - 0.96(0.005) - 0.02 &> 0.45, \\
0.4608 + 0.01 &< 0.5,
\end{align*}
leaving more than $0.029$~nat of slack for the vanishing costs of exact-window lifting and remote-dimer energy adjustment. This certifies both bounds in Fig.~\ref{fig:windows}(b) at $\beta=0$ and fixed thermal mean energy.

\emph{High-frequency threshold.}---Taking the broad-train limit and then $\Omega\to\infty$ yields the sharp boundary $k \sim \Omega^2/2$. For $k > (1+\delta)\Omega^2/2$, choosing $1/2 < v < (1+\delta)/2$ in the upper Hermite bracket makes $Q_k(v\Omega^2)$ decay exponentially in $\Omega^2$. For $k < (1-\delta)\Omega^2/2$, condition on $(U_0,V_0)$: $\sgn\,F_\Omega$ is a shifted square wave in $G$ containing only odd harmonics. Subtract its first $k+1$ Lebesgue oscillator-function projections. Bounded Fej\'er sums and Fourier invariance of $\varphi_n$ bound the $n$th coefficient by $C\sum_{j\ge 1}|\varphi_n(j\Omega)|/j$, while Mehler's diagonal identity gives for every $0<u<1$
\begin{align*}
|\varphi_n(x)|^2 \le \bigl[\pi(1-u^2)\bigr]^{-1/2}
  u^{-n} e^{-(1-u)x^2/(1+u)}.
\end{align*}
Picking $u$ close enough to $1$ that $(1-\delta)\log(1/u)/2 < (1-u)/(1+u)$ makes the subtracted sum have sup norm $O_\delta(e^{-c_\delta\Omega^2})$. The normalized remainder annihilates all degree-$\le k$ polynomials in $G$ conditionally on $(U_0,V_0)$ and pairs with $F_\Omega$ to $\sqrt{2/\pi}-o(1)$, establishing the sharp step from $a\sqrt{2/\pi}$ to $0$ across $k \sim \Omega^2/2$.

\end{document}